\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage[hidelinks,hypertexnames=false,pdfauthor={Qiyuan Gu},pdftitle={A proof of the Bost conjecture}]{hyperref}
\usepackage[nameinlink,noabbrev,capitalize]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{condition}[theorem]{Condition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\theoremstyle{plain}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{condition}{Condition}{Conditions}
\Crefname{definition}{Definition}{Definitions}

\Crefname{section}{Section}{Sections}
\Crefname{figure}{Figure}{Figures}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\EG}{\underline E G}
\DeclareMathOperator{\Susp}{Susp}
\newcommand{\ci}{\mathrm{CI}}
\newcommand{\Ktop}{K^{\mathrm{top}}}
\newcommand{\cK}{\mathcal K}
\DeclareMathOperator{\Ad}{Ad}
\newcommand{\Ball}{\mathbb B}
\DeclareMathOperator{\Res}{Res}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathop{}\!d}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\prop}{prop}

\DeclareMathOperator*{\colim}{colim}
\newcommand{\corr}{\mathfrak p}
\newcommand{\Gh}{\widehat G}
\newcommand{\ban}{\mathrm{ban}}
\newcommand{\Ind}{\operatorname{Ind}}
\setlist[enumerate]{leftmargin=2.5em,label=\textup{(\roman*)},itemsep=2pt}
\allowdisplaybreaks[1]
\newcommand{\displayglue}{%
  \abovedisplayskip=9pt plus 2pt minus 4pt
  \belowdisplayskip=9pt plus 2pt minus 4pt
  \belowdisplayshortskip=6pt plus 2pt minus 3pt
}
\title{A proof of the Bost conjecture}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA.
Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Bost's conjecture asserts that the assembly map from the equivariant \(K\)-homology of the classifying space for proper actions to the topological \(K\)-theory of the \(L^1\) crossed product is an isomorphism. We prove it for every second countable locally compact group and every real or complex \(C^*\)-algebra with a strongly continuous action of the group, answering a question of L\"uck and Schick. Consequently the Baum--Connes assembly map is injective, respectively surjective, exactly when the map from the \(K\)-theory of the \(L^1\) crossed product to that of the reduced crossed product is, and the same holds for the maximal crossed product. In particular, the Novikov conjecture and the stable Gromov--Lawson--Rosenberg conjecture would follow from the injectivity of \(K_*(\ell^1(G))\to K_*(C^*_{\max}(G))\) for all discrete groups \(G\). For a discrete group \(G\), the trace of every idempotent matrix over \(\ell^1(G)\) lies in the subring of \(\mathbb Q\) generated by the inverses of the orders of the finite subgroups, and \(\ell^1(G)\) has no idempotents other than \(0\) and \(1\) when \(G\) is torsion-free. The main step is a vanishing theorem for \(L^1\) crossed products: it suffices to prove vanishing for the open almost connected subgroups. We establish this reduction by transferring an idempotent to a matrix of small propagation on a space of probability measures and taking exterior products with Bott classes.
\end{abstract}
\displayglue

\section{Introduction}\label{sec:intro}

For a locally compact group \(G\), the reduced group \(C^*\)-algebra \(C^*_r(G)\) is the closure of the convolution algebra \(L^1(G)\) in the left regular representation. The Baum--Connes conjecture~\cite{BCH} describes the topological \(K\)-theory of \(C^*_r(G)\) by the equivariant \(K\)-homology \(\Ktop_*(G)\) of the classifying space \(\EG\) for proper actions. The assembly map \(\Ktop_*(G)\to K_*(C^*_r(G))\) sends the class of a \(G\)-equivariant elliptic operator on a proper cocompact \(G\)-manifold to its higher index. For introductions to this conjecture we refer to~\cite{Val,MV}. Bost conjectured that the same group describes the \(K\)-theory of \(L^1(G)\), through an assembly map \(\Ktop_*(G)\to K_*(L^1(G))\) whose composite with the map induced by the inclusion \(L^1(G)\to C^*_r(G)\) is the Baum--Connes map; see~\cite[Section~2.5]{Ska} and~\cite[Section~1.2]{Laf}. Lafforgue defined this map by descent in his Banach \(KK\)-theory, which also gives the formulation with coefficients in a \(G\)-\(C^*\)-algebra~\cite[Section~1.7]{LafInv}, \cite[Section~1.8]{Laf}.

Unless otherwise stated, \(G\) is a second countable locally compact Hausdorff group. A \(G\)-\(C^*\)-algebra is a real or complex \(C^*\)-algebra \(A\) with a strongly continuous action \(g\mapsto\alpha_g\) by \(*\)-automorphisms. We write
\[
                  L_G(A)=L^1(G,A)
\]
for the Banach algebra of Bochner integrable functions, with norm \(\int_G\|f(g)\|\dd g\) and product
\begin{equation}\label{eq:twist}
          (f*k)(h)=\int_G f(g)\alpha_g\big(k(g^{-1}h)\big)\dd g .
\end{equation}
We take topological \(K\)-theory over the ground field \(\F=\R\) or \(\C\). In this notation the conjecture with coefficients reads as follows.

\begin{conjecture}[Bost conjecture with coefficients~{\cite[Section~1.8]{Laf}}]\label{conj:bost}
For every second countable locally compact group \(G\), every complex \(G\)-\(C^*\)-algebra \(A\) and every \(j\in\Z\), the assembly map \(\mu^1_{G,A}\colon \Ktop_j(G,A)\to K_j(L_G(A))\) is an isomorphism.
\end{conjecture}

The algebra \(L^1(G)\) has better formal properties than \(C^*_r(G)\). For discrete groups it is functorial under arbitrary group homomorphisms~\cite[Section~6.d]{LS}. In the homotopy-theoretic formulation~\cite[Theorem~1.8 and (1.4)]{BEL}, the Bost conjecture with coefficients passes to directed colimits of discrete groups along injections. For arbitrary structure maps, validity for all subgroups at each stage implies validity for all subgroups of the colimit. This last assertion fails for the Baum--Connes conjecture with coefficients~\cite[Section~4.e]{LS}. Lafforgue related the two conjectures. For \(G\) in his class \(\mathcal C'\), he proved the isomorphism for every \(G\)-\(C^*\)-algebra of coefficients and every unconditional completion of \(C_c(G)\), including \(L^1(G)\)~\cite[Theorem~0.0.2]{LafInv}. For a noncompact group with Kazhdan's property~(T), the \(\gamma\)-element cannot be joined to \(1\) in Kasparov's \(KK\)-theory, whereas Banach \(KK\)-theory has no such obstruction~\cite[Introduction]{LafInv}. For discrete groups in \(\mathcal C'\) with property~(RD) a suitable unconditional completion has the same \(K\)-theory as \(C^*_r(G)\), and Lafforgue deduced the Baum--Connes conjecture for these groups~\cite[Corollary~0.0.4]{LafInv}. They include cocompact lattices in \(SL_3(\R)\) and in \(SL_3(F)\) for a nonarchimedean local field \(F\), which have property~(T); see also~\cite{Ska}.

The class \(\mathcal C'\) contains the groups with the Haagerup property and the groups acting properly by isometries on symmetric spaces of noncompact type. In the discrete case it also contains the word-hyperbolic groups by the metric construction of Mineyev and Yu~\cite[Theorem~17]{MY}. Bartels, Echterhoff and L\"uck~\cite[Theorem~1.9(iii)]{BEL} proved the conjecture with coefficients for subgroups of directed colimits of hyperbolic groups. Paravicini showed that the conjecture with separable \(C^*\)-algebra coefficients passes to open subgroups~\cite[Theorem~3.7]{Par}, and that a group acting on an oriented tree satisfies it if and only if the vertex stabilizers do~\cite[Theorem~4.2]{Par}.

The conjecture is closely tied to questions about idempotents. For a torsion-free discrete group \(G\), Kaplansky's idempotent conjecture asserts that the group algebra \(k[G]\) over any field \(k\) has no idempotents other than \(0\) and \(1\). The Kadison--Kaplansky conjecture asserts the same for projections in \(C^*_r(G)\). Baum and Connes conjectured a range for the canonical trace on \(K_0(C^*_r(G))\). L\"uck deduced a modified version from surjectivity of the Baum--Connes assembly map~\cite[Theorem~0.3]{Lue}. Berrick, Chatterji and Mislin formulated the \(\ell^1\)-Bass conjecture on the Hattori--Stallings traces of idempotent matrices over \(\ell^1(G)\). They proved it for countable groups whose Bost assembly map is rationally surjective in degree zero~\cite[Theorem~1.4]{BCM}, and deduced that \(\ell^1(G)\) then has no idempotents other than \(0\) and \(1\) if \(G\) is torsion-free~\cite[Corollary~1.6]{BCM}.

In September and October 2026 OpenAI settled several of these questions. The Baum--Connes conjecture without coefficients fails: there is a torsion-free group for which the assembly map is not rationally injective~\cite{OAIinj}, and a finitely generated group for which it is not surjective~\cite{OAIsur}. Counterexamples to the conjecture with coefficients had been constructed earlier by Higson, Lafforgue and Skandalis~\cite{HLS}. There is also a torsion-free group whose reduced group \(C^*\)-algebra contains a projection other than \(0\) and \(1\)~\cite{OAIkk}. On the other hand, OpenAI proved Kaplansky's idempotent conjecture in characteristic zero~\cite{OAIkap} and the \(\ell^1\)-Bass conjecture~\cite{Bass} for all discrete groups. L\"uck and Schick then reviewed the related conjectures~\cite{LS}. No counterexample to the Bost conjecture was known, and they asked whether the Bost conjecture with coefficients holds for all discrete groups~\cite[Question~6.1]{LS}. We show that it does.

\begin{theorem}\label{thm:bost}
For every second countable locally compact group \(G\), every real or complex \(G\)-\(C^*\)-algebra \(A\) and every \(j\in\Z\), the Bost assembly map
\[
            \mu^1_{G,A}\colon \Ktop_j(G,A)\longrightarrow K_j(L_G(A))
\]
is an isomorphism.
\end{theorem}

The coefficient algebra need not be separable or unital. In particular, taking \(A=\C\) with the trivial action gives the conjecture for \(L^1(G)\). \Cref{cor:discrete} extends the theorem to arbitrary discrete groups, including uncountable ones.

\begin{corollary}\label[corollary]{cor:comparison}
The Baum--Connes assembly map for \(G\) with coefficients in \(A\) is injective, respectively surjective, in degree \(j\) if and only if the comparison map
\[
                   K_j(L_G(A))\longrightarrow K_j(A\rtimes_rG)
\]
is injective, respectively surjective.
\end{corollary}

For discrete groups and trivial coefficients this equivalence was observed by L\"uck and Schick~\cite[Theorem~5.12]{LS}. For the groups of~\cite{OAIinj} and~\cite{OAIsur}, the map \(K_*(\ell^1(G))\to K_*(C^*_r(G))\) is therefore not rationally injective, respectively not surjective. L\"uck and Schick showed that the groups of~\cite{OAIinj} satisfy the open conjectures reviewed in~\cite{LS}, except possibly the Bost conjecture~\cite[Theorem~6.5]{LS}. By \Cref{thm:bost} the exception does not occur.

\begin{corollary}\label[corollary]{cor:maximal}
The assembly map for \(G\) with coefficients in \(A\) and the maximal crossed product \(A\rtimes_{\max}G\) is injective, respectively surjective, in degree \(j\) if and only if the map
\[
                   K_j(L_G(A))\longrightarrow K_j(A\rtimes_{\max}G)
\]
induced by the inclusion is injective, respectively surjective.
\end{corollary}

L\"uck and Schick propose the injectivity of the assembly map for the maximal group \(C^*\)-algebra of every discrete group, over \(\R\) and over \(\C\), as a particularly relevant open question~\cite[Conjecture~4.1]{LS}. It implies the Novikov conjecture, and its real version implies the stable Gromov--Lawson--Rosenberg conjecture by work of Stolz~\cite[Sections~1 and~4.f]{LS}. By \Cref{cor:maximal} with \(A=\R\) and \(A=\C\), both conjectures would follow if \(K_*(\ell^1(G))\to K_*(C^*_{\max}(G))\) were injective for every discrete group \(G\), over \(\R\) and over \(\C\). For the groups of~\cite{OAIinj} the maximal assembly map is injective~\cite[Theorem~6.5]{LS}, so \(K_*(\ell^1(G))\to K_*(C^*_{\max}(G))\) is injective, whereas \(K_*(\ell^1(G))\to K_*(C^*_r(G))\) is not rationally injective.

For a discrete group \(G\) let \(\Lambda^G\subset\mathbb Q\) be the ring obtained from \(\Z\) by inverting the orders of all finite subgroups of \(G\), and for a square matrix \(e=(e_{ij})\) over \(\ell^1(G)\) let \(\operatorname{tr}(e)=\sum_ie_{ii}(1)\) be its canonical trace.

\begin{corollary}\label[corollary]{cor:trace}
Let \(G\) be a discrete group. For every idempotent matrix \(e\) over \(\ell^1(G)\) we have \(\operatorname{tr}(e)\in\Lambda^G\).
\end{corollary}

For every \(r\in(0,1)\), Yu~\cite{Yu} constructed a finitely generated group \(G_r\) and a projection in \(C^*_r(G_r)\) of trace \(r\). For irrational \(r\), \Cref{cor:trace} shows that its class is not in the image of \(K_0(\ell^1(G_r))\); L\"uck and Schick noted that this would follow from the Bost conjecture for these groups~\cite[Section~6.c]{LS}.

\begin{corollary}\label[corollary]{cor:idempotent}
Let \(G\) be a torsion-free discrete group. Then the canonical trace of every idempotent matrix over \(\ell^1(G)\) is an integer, and \(\ell^1(G)\) contains no idempotents other than \(0\) and \(1\).
\end{corollary}

We prove \Cref{cor:comparison,cor:maximal,cor:trace,cor:idempotent} in \Cref{sec:consequences}.

Earlier proofs of the Bost conjecture use the geometry of a proper action of the group. Lafforgue's arguments require a proper isometric action on a space of nonpositive curvature or on a strongly bolic metric space, and the inheritance results of Bartels, Echterhoff and L\"uck and of Paravicini propagate the conjecture along colimits, to open subgroups and along actions on trees. A general locally compact group has no such structure. The totally disconnected group \(G/G^\circ\), where \(G^\circ\) is the identity component, has a compact open subgroup \(U\) by van Dantzig's theorem~\cite[TG.~39]{vD}, and \(G\) acts on the discrete coset space \((G/G^\circ)/U\). After reduction to the case where \(G/G^\circ\) is compactly generated, this coset space admits a connected locally finite invariant graph, which need not be a tree or satisfy any curvature condition. The stabilizers contain \(G^\circ\), so the action is not proper when \(G^\circ\) is noncompact. Moreover, an argument that applied equally to \(C^*_r(G)\) in place of \(L^1(G)\) would prove the Baum--Connes conjecture, which fails for the groups above. Our proof combines estimates in exponentially weighted \(L^1\)-norms on this graph with a decomposition over stabilizers of finite sets of vertices.

A group \(H\) is \emph{almost connected} if \(H/H^\circ\) is compact. The open almost connected subgroups of \(G\) are exactly the inverse images of compact open subgroups of \(G/G^\circ\). For almost connected groups the vanishing statement we need follows from Lafforgue's methods after passing to a Lie quotient. The new step is the following reduction.

\begin{theorem}\label{thm:open}
Let \(A\) be a separable complex \(G\)-\(C^*\)-algebra. If
\[
                    K_*(L_H(A))=0
\]
for every open almost connected subgroup \(H\) of \(G\), then \(K_*(L_G(A))=0\).
\end{theorem}

\Cref{thm:open} concerns vanishing for one fixed algebra \(A\). Paravicini's theorem~\cite[Theorem~3.7]{Par} says that if the Bost assembly map is an isomorphism for all separable coefficients on \(G\), then it is an isomorphism for all separable coefficients on each open subgroup.

To prove \Cref{thm:open} we transfer idempotents to matrices of small propagation over a coset space. Let \(G\) act continuously and transitively by automorphisms on the vertex set \(X\) of a connected locally finite graph, with graph distance \(d_X\). We fix \(o\in X\) and put \(\lambda_X(g)=d_X(o,go)\). Let \(A\) be a separable complex \(G\)-\(C^*\)-algebra, and let \(B=L_G(A)^+\) be the unitization, with a new identity even if \(L_G(A)\) is unital. We write an element of \(B\) as \(b1+f\) with \(b\in\C\) and \(f\in L_G(A)\).

\begin{definition}\label{def:propagation}
For a square matrix \(v=(b_{ij}1+f_{ij})\) over \(B\) we put
\[
            \|v\|=\max_i\sum_j\big(|b_{ij}|+\|f_{ij}\|_1\big),
\]
and we call \(\|v^2-v\|\) the \emph{defect} of \(v\). Let \(z=(z_i)\) be a list of finitely supported probability measures on \(X\), one for each index. The \emph{propagation} \(\prop_z(v)\) is the largest of the numbers \(\|z_i-z_j\|_1\) with \(b_{ij}\ne0\) and of the essential suprema of \(\|z_i-gz_j\|_1\) over \(\{g:f_{ij}(g)\ne0\}\), the empty supremum being zero. If the defect is less than \(1/4\), the binomial series defines the \emph{idempotent correction}
\begin{equation}\label{eq:corr}
 \corr(v)=\tfrac12+(v-\tfrac12)\big(1+4(v^2-v)\big)^{-1/2},
\end{equation}
which is an idempotent.
\end{definition}

A matrix of propagation zero has its \(ij\)-entry supported on the elements carrying \(z_j\) to \(z_i\). We write \(e^{-\omega(n)}\) for a bound which is \(o(e^{-cn})\) for every fixed \(c>0\). The following theorem is the main new result of the paper.

\begin{theorem}[Transfer theorem]\label{thm:transfer}
Let \(p=(b_{ij}1+f_{ij})\) be an idempotent matrix over \(B\) such that
\[
          \int_G e^{\kappa_0\lambda_X(g)}\|f_{ij}(g)\|\dd g<\infty
\]
for some \(\kappa_0>0\) and all \(i,j\). Then there are finite square matrices \(p_n\) over \(B\) and lists \(z^{(n)}\) of finitely supported probability measures on \(X\) such that \(|\supp z^{(n)}_i|\) is bounded independently of \(n,i\) and
\begin{equation}\label{eq:small}
       \prop_{z^{(n)}}(p_n)\longrightarrow0,\qquad
       \|p_n\|\le e^{O(n)},\qquad \|p_n^2-p_n\|\le e^{-\omega(n)} .
\end{equation}
For all sufficiently large \(n\), there is an integer \(d^-_n\ge0\) such that
\begin{equation}\label{eq:class}
                  [\corr(p_n)]=[p]+[1_{d^-_n}]\quad\text{in }K_0(B).
\end{equation}
\end{theorem}

By the Dirac triangle and the comparison lemma for proper algebras, it suffices to prove that \(K_*(L_G(N))=0\) for weakly contractible separable complex \(G\)-\(C^*\)-algebras \(N\). Such an algebra restricts to zero in equivariant \(KK\)-theory for every compact subgroup, so it remains weakly contractible on restriction to an open subgroup. For almost connected groups the required vanishing follows from Lafforgue's homotopy on a Lie quotient with amenable kernel. \Cref{thm:open} then applies to \(G\). We give the details in \Cref{sec:assembly}.

The proof of \Cref{thm:open} starts with a support condition. Suppose the indices of a matrix over \(L_G(A)\) are labelled by points \(\mathfrak z_i\) of a discrete \(G\)-set with open stabilizers. If each \(ij\)-entry is supported on \(\{g:g\mathfrak z_j=\mathfrak z_i\}\), the matrix decomposes into blocks over crossed products by stabilizers. \Cref{thm:transfer} gives matrices for which the labels are probability measures on a coset space and \(g\mathfrak z_j\) is close to \(\mathfrak z_i\) on the support of the \(ij\)-entry. We use gaps between the masses and exterior products with Bott classes to obtain exact agreement of finite sets under translation.

The public repository \url{https://github.com/FireflySentinel/bost-conjecture} contains a Lean formalization of the proof.

\section{From small propagation to vanishing}\label{sec:graph}

We prove \Cref{thm:open} using \Cref{thm:transfer}. Throughout this section \(A\) is a separable complex \(G\)-\(C^*\)-algebra and \(K_*(L_H(A))=0\) for every open almost connected subgroup \(H\) of \(G\). We put \(\mathfrak I=L_G(A)\).

\subsection{The coset graph and transfer of idempotents}

Choose a compact open subgroup \(U\) of \(G/G^\circ\)~\cite[TG.~39]{vD}. It suffices to consider the case where \(G/G^\circ\) is compactly generated. Indeed, \(G/G^\circ\) is the directed union of its compactly generated open subgroups containing \(U\), since any compact set together with \(U\) generates such a subgroup. Their inverse images \(G_i\) in \(G\) are open with identity component \(G^\circ\). Every open almost connected subgroup of \(G_i\) is open and almost connected in \(G\). The compactly generated case therefore gives \(K_*(L_{G_i}(A))=0\). Extension by zero identifies these crossed products with closed subalgebras of \(\mathfrak I\) whose union contains \(C_c(G,A)\). Since \(K\)-theory commutes with the closure of a directed union of closed subalgebras~\cite[3.3, 5.2.4, 5.5.1 and 8.1.5]{Bla}, the assertion follows.

Assume from now on that \(G/G^\circ\) is compactly generated. We choose a compact symmetric generating set \(\mathcal G\) containing the identity. On \(X=(G/G^\circ)/U\) we join \(xU\) to \(xkU\) for \(k\in U\mathcal GU\), omitting loops. This is a connected locally finite graph since \(U\mathcal GU\) has finite image in \((G/G^\circ)/U\). The action of \(G\) through \(G/G^\circ\) is continuous and transitive, and we take \(o=U\).

Let \(\mathfrak z_i\), for \(1\le i\le d_1\), be nonempty tuples of the same length, each component a finitely supported probability measure on \(X\). The matrices \(f\in M_{d_1}(\mathfrak I)\) such that, for almost every \(g\in G\),
\begin{equation}\label{eq:orbit}
                 f_{ii'}(g)\ne0\quad\Longrightarrow\quad
                          g\mathfrak z_{i'}=\mathfrak z_i
\end{equation}
form a closed subalgebra by \eqref{eq:twist}.

\begin{lemma}\label[lemma]{lem:orbits}
The algebra defined by \eqref{eq:orbit} is a finite direct sum of matrix algebras over \(L_H(A)\), with \(H\) open and almost connected. Its \(K\)-groups vanish.
\end{lemma}
\begin{proof}
We group the indices according to the \(G\)-orbits of these tuples. By \eqref{eq:orbit} entries between different orbits vanish. For the set \(\mathcal O\) of indices in one orbit we choose a representative \(\mathfrak z\), elements \(s_i\in G\) with \(\mathfrak z_i=s_i \mathfrak z\), and we let \(H=G_{\mathfrak z}\). In \(G/G^\circ\) the stabilizer of \(\mathfrak z\) contains the pointwise stabilizer of the union of the supports of its coordinates. The latter is an intersection of finitely many compact open subgroups and has finite index in the former, since the union is finite and nonempty. Thus \(H/G^\circ\) is compact open in \(G/G^\circ\), and \(H\) is open and almost connected.

The \(ii'\)-entry in this orbit is supported on \(s_iHs_{i'}^{-1}\), and the corresponding block is isomorphic as a Banach algebra to \(M_{|\mathcal O|}(L_H(A))\). We use the restriction of Haar measure to \(H\), extend each entry by zero to \(G\), and define the isomorphism by
\begin{equation}\label{eq:translate}
              (f_{ii'})\longmapsto
                        \big(u_{s_i} f_{ii'} u_{s_{i'}}^{-1}\big)_{ii'} .
\end{equation}
Here \(u_s\) acts as a multiplier. On the measure \(f(g)\dd g\), left multiplication translates \(g\) to \(sg\) and applies \(\alpha_s\) to the coefficient, and right multiplication translates \(g\) to \(gs\). Both preserve total variation and absolute continuity. In particular, right translation includes the modular factor when written in terms of densities. Adjacent multipliers cancel in a product, and translating back gives the inverse. The assertion on \(K\)-theory follows from the hypothesis on \(H\) and matrix stability.
\end{proof}

We write \(\operatorname{sc}\colon B\to\C\) for the scalar quotient. To prove \(K_0(\mathfrak I)=0\) it suffices to show that
\[
                      [p]=[\operatorname{sc}(p)1]\quad\text{in }K_0(B)
\]
for every idempotent matrix \(p\) over \(B\). We first use \Cref{thm:transfer} to obtain small propagation. The following norm conventions apply to any graph and action as in that theorem. In particular, \(\lambda_X(g)=d_X(o,go)\) is a continuous symmetric subadditive length.

We give \(\Gh=\{\star\}\sqcup G\) the measure \(d\widehat g=\delta_\star+dg\), where \(\star\ne e\) represents the adjoined identity. We write \(\bar\star=e\) and \(\bar g=g\) for \(g\in G\). A product in \(\Gh\) is \(\star\) if every factor is \(\star\), and the product of the barred elements in \(G\) otherwise. A coefficient at \(\star\) belongs to \(\C1\subset A^+\), and a coefficient on \(G\) belongs to \(A\). The action on \(A\) extends to \(A^+\) by fixing the scalars. In this notation the norm and the propagation of \Cref{def:propagation} are
\[
       \|v\|=\max_i\sum_j\int_{\Gh}\|v_{ij}(g)\|\dd\widehat g
\]
and
\begin{equation}\label{eq:prop}
    \prop_z(v)=\max_{i,j}\operatorname*{ess\,sup}_{g:\,v_{ij}(g)\ne0}
                                   \|z_i-\bar g z_j\|_1 ,
\end{equation}
with the empty supremum taken to be zero.

\begin{lemma}\label[lemma]{lem:calculus}
For square matrices \(v,w\) of the same size over \(B\), the row norm is submultiplicative and \(\prop_z(vw)\le\prop_z(v)+\prop_z(w)\). If \(\|v^2-v\|<1/4\), then \(\corr(v)\) lies in every closed unital subalgebra containing \(v\).
\end{lemma}
\begin{proof}
The norm bound follows from \eqref{eq:twist}. For a product of two nonzero factors with intermediate index \(k\) and group variables \(g,h\in\Gh\), the triangle inequality gives
\[
 \|z_i-\bar g\bar h z_j\|_1
 \le\|z_i-\bar g z_k\|_1+\|z_k-\bar h z_j\|_1.
\]
The bounds for the factors hold almost everywhere, so convolution gives the propagation bound. The last assertion follows by norm convergence of the series in \eqref{eq:corr}.
\end{proof}

We fix the input size \(d_0\) and put \(\cD=M_{d_0}(B)\). For a matrix of coefficients over \(A^+\) let \(|\cdot|_{\mathrm r}\) denote the maximum row sum of the norms of its entries. For \(p\in\cD\) and \(\kappa_0\ge0\) put
\begin{equation}\label{eq:moment}
         \|p\|_{\kappa_0}=\int_{\Gh}e^{\kappa_0\lambda_X(\bar g)}
                                 |p(g)|_{\mathrm r}\dd\widehat g .
\end{equation}
The elements with finite norm form a Banach algebra by \eqref{eq:twist} and subadditivity of \(\lambda_X\). We give \(\cD\) the norm \(\|\cdot\|_0\), so that \(\|p\|\le\|p\|_0\le d_0\|p\|\).

Returning to the coset graph, we may assume \(\|p\|_{\kappa_0}<\infty\) for some \(\kappa_0>0\). We truncate its density on \(G\) to \(\lambda_X\le L_0\), keeping the scalar part. For large \(L_0\), every \(v\) on the segment from \(p\) to the truncation satisfies \(\|v^2-v\|_0<1/8\). At the truncated end \(v^2-v\) is supported on \(\lambda_X\le2L_0\), so \(\|v^2-v\|_{\kappa_0}<1/4\) for sufficiently small \(\kappa_0>0\). Correction by \eqref{eq:corr} gives a homotopy to an idempotent of finite \(\|\cdot\|_{\kappa_0}\)-norm with the same scalar part.

\subsection{Mass gaps and the support condition}

We apply \Cref{thm:transfer} to \(p\) and write \(z_i=z_i^{(n)}\) for the measures labelling \(p_n\). Fix an integer \(N_\Sigma\ge1\) bounding all their support sizes. A gap between consecutive masses singles out a finite set which is unchanged by small perturbations.

\begin{definition}\label{def:gaps}
Let \(z\) be a probability measure on \(X\) supported on at most \(N_\Sigma\) points, with masses \(z_{(1)}\ge z_{(2)}\ge\cdots\) in decreasing order, padded with zeros. We put
\[
        l_j(z)=j\big(z_{(j)}-z_{(j+1)}\big),\qquad 1\le j\le N_\Sigma.
\]
If \(l_j(z)>0\), we write \(z^{[j]}\) for the uniform probability measure on the \(j\) points of greatest mass; if \(l_j(z)=0\) we put \(z^{[j]}=z\).
\end{definition}

\begin{lemma}\label[lemma]{lem:heavy}
The functions \(l_j\) are \(G\)-invariant, nonnegative and \(2j\)-Lipschitz in the \(\ell^1\)-norm, and \(\sum_j l_j=1\).

Let \(z,z'\) be probability measures on \(X\) supported on at most \(N_\Sigma\) points, and let \(1\le j\le N_\Sigma\) with \(\|z-z'\|_1<l_j(z)/(2j)\). Then \(l_j(z')>0\), and \(z\) and \(z'\) have the same \(j\) points of greatest mass. In particular \(z^{[j]}=z'^{[j]}\).
\end{lemma}
\begin{proof}
Translation permutes the masses, and each order statistic changes by at most \(\|z-z'\|_1\). The sum telescopes to \(\sum_j z_{(j)}=1\).

Let \(F\) be the set of the \(j\) points of greatest \(z\)-mass. Each mass changes by less than \(l_j(z)/(2j)=(z_{(j)}-z_{(j+1)})/2\). Hence every point of \(F\) has \(z'\)-mass greater than \(z_{(j)}-(z_{(j)}-z_{(j+1)})/2\), and every other point has \(z'\)-mass less than this number. Thus \(F\) is the set of the \(j\) points of greatest \(z'\)-mass, and \(z'_{(j)}>z'_{(j+1)}\).
\end{proof}

\Needspace{7\baselineskip}
In \Cref{fig:mass-gap}, \(z\) and \(z'\) attain their maxima at \(\xi_1\) and \(\xi_2\), respectively, yet \(z^{[2]}={z'}^{[2]}=(\delta_{\xi_1}+\delta_{\xi_2})/2\).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=.92\linewidth]{figures/mass-gap.pdf}
  \caption{The shaded triangle consists of the probabilities \(w\) on \(\{\xi_1,\xi_2,\xi_3\}\) with \(w_3\le\min(w_1,w_2)\), where \(w_i=w(\xi_i)\). The hexagon bounds the \(\ell^1\)-ball of radius \(l_2(z)/4\) about \(z\), which contains \(z'\).}
  \label{fig:mass-gap}
\end{figure}

Since the gaps sum to one by \Cref{lem:heavy}, for each row \(i\) there is a \(j\) with \(l_j(z_i)\ge 1/N_\Sigma\). This \(j\) may depend on \(i\), so we introduce one sphere for each possible \(j\). We write
\[
                        \Sigma=(\mathbb S^2)^{N_\Sigma},\qquad \mathbb S^2=(\R_\theta\times\R_\upsilon)^+ .
\]
\Needspace{7\baselineskip}
\noindent For a class in \(K_0(C(\Sigma,B))\) we write \([\,\cdot\,]_{\mathrm{red}}\) for its component reduced in all the spheres, obtained by subtracting successively the pullback of its value at each base point. Evaluation at the base point is split by constant functions, and its kernel on the algebra is a double suspension. Thus exterior multiplication by the \(N_\Sigma\) Bott classes gives an injection
\begin{equation}\label{eq:bottinj}
               \beta^{N_\Sigma}\colon K_0(B)\longrightarrow K_0(C(\Sigma,B))
\end{equation}
onto the fully reduced summand by Bott periodicity~\cite[Theorem~2.3.3 and Proposition~2.3.8]{Kar}.

\begin{definition}\label{def:support}
We put \(\varsigma=1/(20N_\Sigma)\), and for a finite parameter \((\theta,\upsilon)=((\theta_j,\upsilon_j))_{j=1}^{N_\Sigma}\in\R^{2N_\Sigma}\) let \(\mathcal A(\upsilon)=\{j:\upsilon_j\ge6\varsigma\}\). A matrix \(v\) over \(C(\Sigma,B)\) satisfies the \emph{support condition} at \((\theta,\upsilon)\) if, for all indices \(i,i'\) and almost every \(g\in\Gh\),
\begin{equation}\label{eq:match}
        v_{ii'}(\theta,\upsilon)(g)\ne0
      \quad\Longrightarrow\quad
        z_i^{[j]}=\bar g\, z_{i'}^{[j]}\quad\text{for all }j\in\mathcal A(\upsilon).
\end{equation}
All copies of an index \(i\) carry the same measure \(z_i\).
\end{definition}

\subsection{Vanishing on the cells and the Bott construction}

We represent each sphere by a closed square with its boundary collapsed to infinity, identifying its interior with \(\R^2\) by increasing homeomorphisms in the two coordinates, and we cut the product of the squares by all the hyperplanes \(\upsilon_j=6\varsigma\). We fix any finite list of measures \(z_i\) as above, allowing repeated indices, and denote the total number of indices by \(d_\Sigma\). Let \(\mathcal J\) be the algebra of continuous \(M_{d_\Sigma}(\mathfrak I)\)-valued functions on the product which vanish on the outer boundary and on the region where all \(\upsilon_j\le6\varsigma\), and which satisfy \eqref{eq:match} elsewhere. We view \(\mathcal J\) as a closed subalgebra of \(C(\Sigma,M_{d_\Sigma}(\mathfrak I))\).

\begin{lemma}\label[lemma]{lem:cells}
We have \(K_*(\mathcal J)=0\). If an idempotent \(e\in M_{d_\Sigma}(C(\Sigma,B))\) satisfies \eqref{eq:match} at every finite parameter and \(e=\operatorname{sc}(e)1\) on the outer boundary and wherever all \(\upsilon_j\le6\varsigma\), then
\[
                    [e]=[\operatorname{sc}(e)1]\quad\text{in } K_0(C(\Sigma,B)).
\]
\end{lemma}
\begin{proof}
The support conditions define a fixed subalgebra \(\mathfrak I_\sigma\subseteq M_{d_\Sigma}(\mathfrak I)\) on each open cell \(\sigma\). Consider a cell with \(\mathfrak I_\sigma\ne0\). Then \(\mathcal A(\upsilon)\ne\varnothing\) for \((\theta,\upsilon)\in\sigma\), and we set
\[
                            \mathfrak z_i=(z_i^{[j]})_{j\in \mathcal A(\upsilon)}.
\]
Then \eqref{eq:match} for \(\mathfrak I\)-valued entries is exactly \eqref{eq:orbit}, so \(K_*(\mathfrak I_\sigma)=0\) by \Cref{lem:orbits}.

If \(\sigma'\) is a face of \(\sigma\), then \(\mathfrak I_{\sigma'}\subseteq \mathfrak I_\sigma\). Indeed \(\mathcal A(\upsilon)\) includes the index \(j\) at equality \(\upsilon_j=6\varsigma\), and the set where sections must vanish is a union of closed cells. Restriction of sections from the \(k\)-skeleton to the \((k-1)\)-skeleton is surjective and has a bounded linear section. On each closed \(k\)-cell we take the given boundary values in \(\mathfrak I_\sigma\) and extend linearly along radii from an interior point, where the extension vanishes. The kernel is
\[
                  \bigoplus_{\dim\sigma=k} C_0(\sigma,\mathfrak I_\sigma),
\]
a finite sum of suspensions of the cell algebras. Its \(K\)-groups vanish. Starting with the vertices, the long exact sequences in \(K\)-theory for the skeleton restrictions~\cite[Section~8.3 and Theorem~9.3.1]{Bla} give \(K_*(\mathcal J)=0\).

For \(e\) as in the statement, \(e-\operatorname{sc}(e)1\in\mathcal J\). Let \(\mathcal J_{\rm sc}\) be the algebra of continuous scalar matrices on \(\Sigma\) satisfying \eqref{eq:match} at all finite parameters. Then \(\operatorname{sc}(e)\in\mathcal J_{\rm sc}\), and \(\mathcal J_{\rm sc}1\) preserves \(\mathcal J\) on either side. The algebra \(\mathcal J+\mathcal J_{\rm sc}1\) is closed by continuity of \(\operatorname{sc}\). In the split extension
\[
         0\longrightarrow\mathcal J\longrightarrow
          \mathcal J+\mathcal J_{\rm sc}1\xrightarrow{\operatorname{sc}}\mathcal J_{\rm sc}
          \longrightarrow0
\]
the ideal has zero \(K\)-groups. Thus \(e\) and \(\operatorname{sc}(e)1\) have the same class in \(K_0(\mathcal J+\mathcal J_{\rm sc}1)\), hence also in \(K_0(C(\Sigma,B))\).
\end{proof}

\begin{proposition}\label[proposition]{prop:bott}
For \(p_n\) as in \Cref{thm:transfer} and \(n\) sufficiently large, there is an idempotent \(p_\Sigma\) over \(C(\Sigma,B)\) with
\[
                 [p_\Sigma]_{\mathrm{red}}=\beta^{N_\Sigma}[\corr(p_n)] .
\]
It satisfies \eqref{eq:match} at every finite parameter. If any coordinate is the base point of its sphere or if \(\upsilon_j\le6\varsigma\) for every \(j\), then \(p_\Sigma=\operatorname{sc}(p_\Sigma)1\).
\end{proposition}

\begin{proof}
\emph{Construction.} We fix a continuous function \(\Theta\colon\R\to \mathbb S^1\) equal to one off a compact interval, of winding number one on the one-point compactification of \(\R\), and continuous functions \(\Upsilon,\Psi\) with values in \([0,1]\) such that
\[
 \begin{aligned}
 \Upsilon(s)&=1\quad(s\le-\varsigma),& \Upsilon(s)&=0\quad(s\ge\varsigma),\\
 \Psi(s)&=1\quad(|s|\le 2\varsigma),& \Psi(s)&=0\quad(|s|\ge 3\varsigma).
 \end{aligned}
\]
We define matrices \(v_0=p_n,v_1,\ldots,v_{N_\Sigma}\) inductively. Given \(v=v_{j-1}\), we evaluate \(\Theta\) at \(\theta_j\) and let \(\mathbf D,\mathbf H\) be the diagonal matrices with entries
\[
       \mathbf D_i=\Upsilon(\upsilon_j-l_j(z_i)),\qquad \mathbf H_i=\Psi(\upsilon_j-l_j(z_i)).
\]
With
\[
\begin{split}
 \mathcal U&=1+\mathbf Dv(\Theta-1),\qquad \mathcal V=1+\mathbf Dv(\Theta^{-1}-1),\\
 \mathcal W&=\begin{pmatrix}1&\mathcal U\\0&1\end{pmatrix}
    \begin{pmatrix}1&0\\-\mathcal V&1\end{pmatrix}
    \begin{pmatrix}1&\mathcal U\\0&1\end{pmatrix}
    \begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 \mathbf p_0=\begin{pmatrix}1&0\\0&0\end{pmatrix},
\end{split}
\]
we put
\begin{equation}\label{eq:Bott}
    v_j=\mathbf p_0+\mathbf H(\mathcal E-\mathbf p_0)\mathbf H,\qquad \mathcal E=\mathcal W\mathbf p_0\mathcal W^{-1}.
\end{equation}
The matrix \(v_j\) equals \(\mathbf p_0\) near the base point of the \(j\)-th sphere.

\medskip
\noindent\emph{The truncation error.}
The matrix \(\mathcal E\) is an idempotent and a polynomial of degree at most six in \(v\). By \Cref{lem:calculus} each step increases propagation by at most a factor of six. Since the number of steps is fixed, along every nonzero product of at most six entries of \(v\) the variation of \(l_j\) is less than \(\varsigma\) for large \(n\). Indeed the gaps are invariant and \(2j\)-Lipschitz by \Cref{lem:heavy}, and the propagation bound holds almost everywhere in each factor of the convolution integral. Fubini's theorem therefore gives the same variation bound for almost every contributing list of increments. If \(\mathbf H_i\ne1\) at one endpoint, then \(|\upsilon_j-l_j(z_i)|>2\varsigma\). Along the product the arguments of \(\Upsilon\) therefore all lie below \(-\varsigma\) or all lie above \(\varsigma\), so \(\mathbf D\) is constant, equal to \(1\) or \(0\), respectively.

For each affected entry the endpoint with \(\mathbf H\ne1\) determines the same value of \(\mathbf D\) for all contributing products. We may thus use this constant in \(\mathcal E-\mathbf p_0\) and multiply the resulting entry by a scalar of absolute value at most one to compute \(\mathcal E-v_j\). For \(\mathbf D=0\) the entry vanishes. For \(\mathbf D=1\),
\[
      \mathcal U\mathcal V-1=\mathcal V\mathcal U-1=(v^2-v)(\Theta-1)(\Theta^{-1}-1).
\]
The off-diagonal blocks of \(\mathcal W\) are \(\mathcal U\mathcal V-1\) and \(1-\mathcal V\mathcal U\). Using \(\mathcal E-\mathbf p_0=[\mathcal W,\mathbf p_0]\mathcal W^{-1}\) and the row norm gives
\[
       \|\mathcal E-v_j\|\le C(1+\|v\|)^C\|v^2-v\|.
\]
By \eqref{eq:small} the initial defect is at most \(e^{-\omega(n)}\). Since \eqref{eq:Bott} is polynomial of bounded degree and \(N_\Sigma\) is independent of \(n\), we have \(\|v_j\|\le e^{O(n)}\) at each step. The identity \(\mathcal E^2=\mathcal E\) and the preceding estimate give
\[
       \|v_j^2-v_j\|\le e^{O(n)}\|v_{j-1}^2-v_{j-1}\|.
\]
Thus \(\|v_j^2-v_j\|\le e^{-\omega(n)}\) throughout the construction. These estimates remain uniform if all the shifts \(l_j(z_i)\) are multiplied by a common factor in \([0,1]\).

\medskip
\noindent\emph{The class.}
Let \(p_\Sigma\) be the correction \eqref{eq:corr} of \(v_{N_\Sigma}\). By the uniform estimates we can move all shifts to zero, correcting the final matrix throughout this homotopy. Next we move the input \(p_n\) along the segment to \(\corr(p_n)\). The length of this segment is at most \(C(1+\|p_n\|)\|p_n^2-p_n\|\), and at zero shifts the truncation estimate needs no propagation bound.

For an exact idempotent \(v\) and \(\mathbf D=\Upsilon(\upsilon_j)\), the truncation leaves \(\mathcal E\) unchanged. On the kernel of \(v\) it equals \(\mathbf p_0\). On \(\operatorname{im}v\) the clutching function is \(\Theta\). Indeed, on this summand \(\mathcal W\) is \(\operatorname{diag}(\Theta,\Theta^{-1})\) at the negative end and the identity at the positive end. The frames \(\mathcal W\binom10 \Theta^{-1}\) and \(\mathcal W\binom10\) on the two half-planes extend by the standard frame at infinity and differ by \(\Theta\) along the equator. With this orientation for \(\beta\), subtraction of the base point value is exterior multiplication by \(\beta\). Applying this in each sphere gives the asserted class.

\medskip
\noindent\emph{The support condition at the original shifts.}
If \(\mathbf H_i=0\) at some step, the copies of \(i\) become isolated from all other original indices and their block has only scalar entries. This holds for all indices if \(\Theta=1\) or if the \(j\)-th coordinate is the base point of its sphere. Subsequent polynomials and diagonal cutoffs preserve this property. Thus before the final correction every nonzero \(\mathfrak I\)-component, and every nonzero scalar component between distinct original indices, has both endpoints satisfying
\begin{equation}\label{eq:ends}
                  |\upsilon_j-l_j(z_i)|<3\varsigma\qquad(1\le j\le N_\Sigma).
\end{equation}
In particular \(l_j(z_i)>3\varsigma\) for every \(j\in\mathcal A(\upsilon)\). For large \(n\) the propagation before correction is less than \(\varsigma/N_\Sigma\), which is smaller than \(l_j(z_i)/(2j)\) for these \(j\). \Cref{lem:heavy}, applied to \(z_i\) and \(\bar gz_{i'}\), together with \((\bar gz_{i'})^{[j]}=\bar g z_{i'}^{[j]}\), gives \eqref{eq:match} for all these \(j\) at once. Scalar entries between copies of the same index satisfy it automatically. At a fixed parameter \eqref{eq:match} defines a closed unital subalgebra by the convolution formula, so the condition persists after correction by \Cref{lem:calculus}.

If all \(\upsilon_j\le6\varsigma\), the gap \(l_j(z_i)\ge1/N_\Sigma=20\varsigma\) available for each \(i\) precludes \eqref{eq:ends}. The matrix remains scalar after correction both in this region and whenever a coordinate is the base point of its sphere.
\end{proof}

\begin{proof}[Proof of \Cref{thm:open} using \Cref{thm:transfer}]
By \Cref{prop:bott,lem:cells}, \([p_\Sigma]=[\operatorname{sc}(p_\Sigma)1]\) in \(K_0(C(\Sigma,B))\). Taking the component reduced in all spheres and using \Cref{prop:bott} and \eqref{eq:class} gives
\[
   \beta^{N_\Sigma}\big([p]+[1_{d^-_n}]\big)
          =\beta^{N_\Sigma}\big([\operatorname{sc}(p)1]+[1_{d^-_n}]\big).
\]
The free summands cancel. By the injectivity of \eqref{eq:bottinj} we obtain \([p]=[\operatorname{sc}(p)1]\), proving \(K_0(\mathfrak I)=0\).

Topological \(K\)-theory is \(2\)-periodic over \(\C\) and \(8\)-periodic over \(\R\)~\cite[Theorems~2.3.2--2.3.3 and Proposition~2.3.8]{Kar}, so it suffices to consider \(j\ge0\). Write \(\Susp^j A=C_0(\R^j,A)\) and identify \(\Susp A\) with \(C_0((0,1),A)\). Evaluation in the suspension variable gives a natural homomorphism \(L_G(\Susp A)\to \Susp L_G(A)\). To see that it induces an isomorphism on \(K\)-theory, compare the evaluation extensions at zero for \(L_G(C_0([0,1),A))\) and \(C_0([0,1),L_G(A))\). Both admit bounded linear sections. The middle algebras are contractible and the map on the quotients is the identity, so the long exact sequences give the isomorphism for the kernels. Iteration yields
\begin{equation}\label{eq:suspension}
                K_0(L_G(\Susp^j A))\cong K_j(L_G(A)).
\end{equation}
The same argument applies to each \(H\). Thus \(\Susp^j A\) satisfies the vanishing hypothesis, and the result in degree zero for \(\Susp^j A\) proves the theorem.
\end{proof}

\section{The index idempotent and the transfer theorem}\label{sec:index}

We return to the general graph and action of \Cref{thm:transfer}. We fix an idempotent \(p\in\cD=M_{d_0}(B)\) with \(\|p\|_{\kappa_0}<\infty\) for some \(\kappa_0>0\). The class of \(p\) must survive a deformation that changes the support of its entries. We use an index idempotent to separate the two requirements. Its class can be read off at one endpoint, while the formula for the idempotent is polynomial and hence controls propagation at the other.

On a \(\Z/2\)-graded space let \(R\) be even and \(S\) odd, with
\begin{equation}\label{eq:relations}
                       RS=SR,\qquad S^2=R^2-R^3.
\end{equation}
Then the matrix
\begin{equation}\label{eq:index}
 \mathcal I(R,S)=
 \begin{pmatrix} R^2 &(1+R)S\\ S&1-R^2\end{pmatrix}
\end{equation}
is idempotent. Each entry denotes the block of the indicated parity. This is the Connes--Skandalis index idempotent~\cite[p.~1172]{CS} with the convention of Connes and Moscovici~\cite[p.~377]{CM}. The identity in the lower right block acts on the whole odd summand.

\begin{proposition}[Finite approximation]\label[proposition]{prop:finite}
Let \(p\) be as in \Cref{thm:transfer}. There are constants \(\eta,\delta,C_{\rm prop}>0\) and a positive integer \(N_X\) with the following property. For every sufficiently large \(n\) there is a continuous path \((R_{\lambda},S_{\lambda})_{0\le\lambda\le1}\) of matrices on a finite free \(\Z/2\)-graded \(B\)-module, with \(R_{\lambda}\) even and \(S_{\lambda}\) odd, satisfying the following conditions in the row norm of \Cref{def:propagation}.
\begin{enumerate}
\item \(R_0=p_{\rm ev}\oplus0\) and \(S_0=0\), where \(p_{\rm ev}\) is an idempotent on the even summand with \([p_{\rm ev}]=[p]\) in \(K_0(B)\).
\item Uniformly in \(\lambda\),
\[
  \begin{aligned}
    \|R_{\lambda}\|+\|S_{\lambda}\| &\le e^{\eta n},\\
    \|R_{\lambda}S_{\lambda}-S_{\lambda}R_{\lambda}\|+\|S_{\lambda}^2-R_{\lambda}^2+R_{\lambda}^3\| &\le e^{-3\eta n}.
  \end{aligned}
\]
\item There is a list \(z\) of probability measures on \(X\), each supported on at most \(N_X\) points, such that
\[
  \max\{\prop_z(R_1),\prop_z(S_1)\}\le C_{\rm prop}n^{-\delta}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \Cref{thm:transfer} using \Cref{prop:finite}]
For the path in \Cref{prop:finite} put \(V_{\lambda}=\mathcal I(R_{\lambda},S_{\lambda})\). To estimate its defect, write \(D_1=RS-SR\) and \(D_2=S^2-R^2+R^3\). Block multiplication gives
\[
  \mathcal I(R,S)^2-\mathcal I(R,S)=
  \begin{pmatrix}
    (1+R)D_2 & (1+R)(RD_1+D_1R)\\
    -(RD_1+D_1R) & (1+R)D_2-D_1S
  \end{pmatrix}.
\]
The norm is at most \(C_0(1+\|R\|+\|S\|)^2(\|D_1\|+\|D_2\|)\). Thus \(\|V_{\lambda}\|\le e^{O(n)}\) and \(\|V_{\lambda}^2-V_{\lambda}\|\le C_1e^{-\eta n}\) uniformly in \(\lambda\). At the two endpoints we have
\[
          V_0=p_{\rm ev}\oplus1_{\rm odd},\qquad
          \prop_z(V_1)\le 2C_{\rm prop}n^{-\delta}.
\]
The propagation bound follows from the degree of \eqref{eq:index} and \Cref{lem:calculus}.

Let \(k=\lceil\log n\rceil\) and set
\begin{equation}\label{eq:finite}
 p_{n,\lambda}=\tfrac12+(V_{\lambda}-\tfrac12)
     \sum_{j=0}^{k}\binom{-1/2}{j}\,[4(V_{\lambda}^2-V_{\lambda})]^j .
\end{equation}
The tail of the binomial series in \eqref{eq:corr} gives, uniformly in \(\lambda\),
\[
  \|p_{n,\lambda}-\corr(V_{\lambda})\|
      \le C_2(1+\|V_{\lambda}\|)(4C_1e^{-\eta n})^{k+1}
      =e^{-\omega(n)} .
\]
Since \(\corr(V_{\lambda})\) is an idempotent of norm at most \(e^{O(n)}\), we have \(\|p_{n,\lambda}\|\le e^{O(n)}\) and \(\|p_{n,\lambda}^2-p_{n,\lambda}\|\le e^{-\omega(n)}\). For \(p_n=p_{n,1}\), \eqref{eq:finite} bounds the propagation by \((2k+1)2C_{\rm prop}n^{-\delta}\), which tends to zero. This proves \eqref{eq:small}. The path \(\lambda\mapsto\corr(p_{n,\lambda})\) joins \(p_{\rm ev}\oplus1_{\rm odd}\) to \(\corr(p_n)\), proving \eqref{eq:class} with \(d^-_n\) equal to the rank of the odd summand.
\end{proof}

The new step in \Cref{prop:finite} is to use concentration along paths in \(X\) to obtain small propagation before idempotent correction while preserving the index class. In \Cref{sec:paths} we solve the formal equation \(\mathsf Q^2=\mathsf P\) with \(\mathsf P\) the action of \(p\) on differential forms and then insert a cutoff (\Cref{prop:algebra}). The resulting kernels \(R,S\) satisfy \eqref{eq:relations} exactly and are supported where the appended intervals have total length \(2\le T\le9\) (\Cref{prop:remainders}). At the zero connection, \(R\) factors through constant forms and recovers \(p\) by \eqref{eq:constant}.

In \Cref{sec:connection} we assign to each path \(x\) a concentration score \(q(x)\) and, where the score is high, a probability measure \(\pi(x)\) on \(X\). We construct a family of connections, starting at zero, for which the transport factor \(\Phi\) at \(\tau=1\) suppresses contributions with a low score at either end or a large change in \(\pi\) under translation (\Cref{prop:transport}). The difficulty is to retain this decay after summing over all increments and form degrees. In \Cref{sec:bounds}, a common Hilbert space representation of the curvature at different times gives the weighted bounds of \Cref{prop:rows} throughout the deformation. In \Cref{sec:finite} we sample the kernels and discard the suppressed entries. Labelling a path of high score by \(\pi(x)\) now gives small propagation, since every remaining entry joins two such measures that nearly agree after translation.

\section{Integral operators on paths}\label{sec:paths}

A product of group increments records the endpoint of an orbit but loses the intermediate vertices. We keep these vertices as successive values of a path, with an interval of variable length for each value. When an interval shrinks to zero, its two adjacent increments merge by \(p*p=p\). On differential forms, Stokes' formula expresses this merger as a boundary term. It is this term that allows us to solve the formal equation in \Cref{prop:algebra} and realize \eqref{eq:relations} exactly.

\subsection{Paths and coefficients}

\begin{definition}\label{def:paths}
Let \(\cP\) be the set of step functions \(x\colon[-1,0]\to X\) with finitely many jumps, values at the jumps being ignored. We call the values on the successive intervals the \emph{labels} of \(x\). For a fixed list of \(m_x+1\) labels the jump times range over a simplex
\[
                         -1\le a_1\le\cdots\le a_{m_x}\le0,
\]
where zero length intervals are deleted and consecutive equal labels are identified. A \emph{compatible form} on \(\cP\) is a family of differential forms on these simplices, smooth up to each face, such that
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item on the face where an interval has length zero, the form restricts tangentially to the form for the list with this interval deleted, and
\item on lists with two consecutive equal labels it is the pullback of the form for the list with these labels identified.
\end{enumerate}
\end{definition}

We use the parity of the form degree. The group acts simultaneously on all labels.

For a list \(\boldsymbol g=(g_0,\ldots,g_m)\in\Gh^{m+1}\) we put
\[
 b_0=e,\quad b_i=\bar g_0\cdots\bar g_{i-1},\quad h=b_{m+1},
 \qquad \Delta=\sum_{i=0}^m\lambda_X(\bar g_i),
\]
and we write \(h^\natural\) for the product in \(\Gh\), so that \(\overline{h^\natural}=h\).
Given \(x\in\cP\), we append to \(x\) intervals with labels \(b_1o,\ldots,b_mo\) and lengths \(u_i\ge0\), and we put \(t_i=\sum_{j\le i}u_j\), \(t_0=0\) and \(T=t_m\). We write \(F_sx\) for the restriction of the resulting function to \([s-1,s]\) in coordinates relative to \(s\). The path used for the column of the kernel is
\begin{equation}\label{eq:column}
                                y=h^{-1}F_Tx .
\end{equation}
Thus both the row and the column are expressed relative to \(o\). When \(T>1\), the last unit interval lies in the appended part, so for fixed increments and interval lengths \(y\) is independent of \(x\). If \(t_i\) survives, its coordinate and differential are
\begin{equation}\label{eq:terminal}
                              t_i-T,\qquad dt_i-dT .
\end{equation}

\Needspace{4\baselineskip}
In \Cref{fig:cuts}, only the jump times \(t_4\) and \(t_5\) survive.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=.84\linewidth]{figures/terminal-window.pdf}
  \caption{The last unit interval, shown enlarged below in coordinates relative to \(T\). Here \(t_3<T-1<t_4\) and adjacent labels are distinct. The area form in the two jump coordinates pulls back to \((dt_4-dT)\wedge(dt_5-dT)\).}
  \label{fig:cuts}
\end{figure}

For an interval \(J\subseteq\R\) and a path, \(\operatorname{Var}_J\) denotes the sum of the jump distances \(d_X(x(v-),x(v+))\) over the jump times \(v\in J\). We write \(V(x)\) for \(\operatorname{Var}_{[-1,0]}(x)\) plus the distance from the last label of \(x\) to \(o\). By \(d_X(b_i o,b_{i+1}o)=\lambda_X(\bar g_i)\), the total variation of the concatenated path is at most \(V(x)+\Delta\). For \(T>1\), \eqref{eq:column} also gives
\begin{equation}\label{eq:suffix}
                    V(y)=V(h^{-1}F_Tx)\le\Delta,
\end{equation}
since the final distance in \(V(y)\) is the distance of the last surviving label of \(F_Tx\) to \(ho\).

For a rectangular or square array of blocks \(v_{ij}\in\cD\) we use the norm
\begin{equation}\label{eq:row}
                         \max_i\sum_j\|v_{ij}\|_0
\end{equation}
which dominates the row norm of \Cref{def:propagation} after the blocks are written out. We choose a Borel representative of \(p\) and form the ordered product
\begin{equation}\label{eq:product}
         W_{\boldsymbol g}=p(g_0)\alpha_{b_1}(p(g_1))\cdots
                                          \alpha_{b_m}(p(g_m)).
\end{equation}
Since the action is isometric, \eqref{eq:moment} and Fubini's theorem give
\begin{equation}\label{eq:productbound}
        \int_{\Gh^{m+1}} e^{\kappa_0\Delta}|W_{\boldsymbol g}|_{\mathrm r}
               \dd\widehat{\boldsymbol g}\le\|p\|_{\kappa_0}^{m+1},
\end{equation}
where \(d\widehat{\boldsymbol g}\) is the product measure.

For a measurable set \(E\subseteq\Gh^{m+1}\) we push \(\one_E W_{\boldsymbol g}\dd\widehat{\boldsymbol g}\) forward under \(\boldsymbol g\mapsto h^\natural\). The result has a density \(W_m(E)\in\cD\). To see this, fix which of the variables are \(\star\). If all of them are \(\star\) we obtain a scalar matrix. Otherwise take the last \(g_j\) belonging to \(G\). For fixed values of the other variables \(h=b_jg_j\), so left invariance of Haar measure changes \(dg_j\) to \(dh\). Bochner integration in the remaining variables gives the required \(A\)-valued entries. In particular, for any measurable \(E'\subseteq\Gh\),
\begin{equation}\label{eq:density}
 \begin{split}
     \|W_m(E)\|_0&\le\int_E |W_{\boldsymbol g}|_{\mathrm r}\dd\widehat{\boldsymbol g},\\
     \one_{E'} W_m(E)&=W_m\big(E\cap\{h^\natural\in E'\}\big).
 \end{split}
\end{equation}
By \eqref{eq:twist} and Fubini's theorem, the product in \(\cD\) of the coefficients for two independent lists \(\boldsymbol g,\boldsymbol g'\) is the pushforward of \(W_{\boldsymbol g}\alpha_h(W_{\boldsymbol g'})\) under multiplication, with the indicated restrictions on each list. If all other factors and restrictions depend on two adjacent increments \(g,g'\) only through their product in \(\Gh\), we may replace them by one increment. Indeed, for prefix \(b\) the two adjacent factors are \(\alpha_b(p(g)\alpha_{\bar g}(p(g')))\), and their integral along multiplication gives \(\alpha_b(p*p)=\alpha_b(p)\), including the scalar part.

For fixed initial labels \(x_0,\ldots,x_{m_x}\) we partition \(\Gh^{m+1}\) according to the values of
\begin{equation}\label{eq:partition}
        (b_i o)_{1\le i\le m},\quad
        (h^{-1}x_j)_{0\le j\le m_x},\quad
        (h^{-1}b_i o)_{1\le i\le m}.
\end{equation}
This is a countable measurable partition since \(X\) is countable and the action is continuous. It is independent of the initial jump times and the appended interval lengths. On each part \(E\), appending intervals and forming the column path are piecewise affine maps in the time coordinates. We write \(L_E\) for the latter map. When \(T>1\) we can omit the middle list in \eqref{eq:partition}. Whenever labels disappear we can combine the corresponding parts by absolute additivity in \eqref{eq:density}.

\subsection{Parallel transport and integration}

We take a \(G\)-invariant real one-form \(\vartheta\) on \(\cP\) with curvature \(\Omega=d\vartheta\), depending only on an interior subinterval of \([-1,0]\). We assume the following condition.

\begin{condition}\label[condition]{cond:reg}
In the coordinates just described, the coefficients of \(\vartheta\) and \(\Omega\), their contractions with \(\partial_s\) after pullback by \((s,x,t)\mapsto F_sx\), and all their derivatives of each fixed order are bounded independently of the labels and time coordinates, for each coordinate separately.
\end{condition}

We write \(F(s,x,t)=F_sx\), and a subscript \(i\) on a form denotes its pullback at the variable time \(s=t_i\). We define
\begin{equation}\label{eq:parallel}
 \begin{split}
 \Phi&=\exp\int_0^T(F^*\vartheta)(\partial_s)\dd s,\qquad
 F^*\Omega=\bar\Omega_s+ds\wedge\mathfrak b_s,\\
 \mathfrak y_i&=\int_{t_{i-1}}^{t_i}\mathfrak b_s\dd s,\qquad \mathfrak b=\sum_{i=1}^m \mathfrak y_i .
 \end{split}
\end{equation}
Thus \(\Phi\) transports the terminal value back to the initial point for the connection \(d+\vartheta\). Exterior differentiation in the coordinates \(a_i,t_j\) gives
\begin{equation}\label{eq:transgress}
          d\mathfrak y_i=\Omega_i-\Omega_{i-1},\qquad
          d\log \Phi=\vartheta_m-\vartheta_0-\mathfrak b,\qquad
          \Omega_i=\bar\Omega_{t_i}+dt_i\wedge\mathfrak b_{t_i}.
\end{equation}
Indeed, separating off \(ds\) in the exterior derivative and integrating gives the fixed-time terms, and differentiating the limits supplies the remaining terms. Under concatenation \(\Phi\) multiplies and the integrals of \(\mathfrak b_s\) add after pullback. For the second assertion the change from \(s\) to \(s-t_i\) adds a multiple of the velocity in the second argument of \(\Omega\), which pairs to zero with the first.

To justify the sum over \(m\), we work with the following test forms.

\begin{definition}\label{def:test}
A \emph{test form} is a compatible \(\cD\)-valued form of bounded degree which is independent of the path on a neighbourhood of \(-1\), the neighbourhood depending on the form, and whose coefficients on a simplex with \(m_x\) jump times have derivatives of order \(\ell\) bounded by \(C_\ell^{m_x+1}\), uniformly in the labels.
\end{definition}

Moving a path forward, taking exterior derivatives and using a connection supported in an interior subinterval all preserve independence near \(-1\).

For a compatible scalar coefficient form \(\mathfrak a_m\) on the concatenated path, invariant under simultaneous translation of the labels and compactly supported in total time, we define
\begin{equation}\label{eq:integral}
 \T_m(\mathfrak a_m)f=\sum_E W_m(E)
            \int_{u_i\ge0} \Phi\,\mathfrak a_m\wedge L_E^*f
\end{equation}
for test forms \(f\). Here we use the partition \eqref{eq:partition} for the given initial labels, and the coefficients act by left multiplication. We use the fibre orientation \(du_1\wedge\cdots\wedge du_m=dt_1\wedge\cdots\wedge dt_m\), with the fibre differentials written first. We write \(\T(\mathfrak a)=\sum_m\T_m(\mathfrak a_m)\) and \(\mathsf P=\T_0(1)\). The latter applies \(f\) to \(\bar g^{-1}x\) and multiplies on the left by the restriction of \(p\) to each corresponding set of increments. For the inclusion \(\mathsf J_\infty\) of \(\cD\) as constant zero-forms this gives \(\mathsf P\mathsf J_\infty=\mathsf J_\infty p\).

\begin{lemma}[Concatenation]\label[lemma]{lem:concat}
Let \(\mathfrak a\) be homogeneous and let \(\mathfrak a\cdot\mathfrak a'\) denote unsigned concatenation, with the second factor starting at the endpoint of the first. Then
\[
   \T_m(\mathfrak a)\T_k(\mathfrak a')
     =(-1)^{k(\deg\mathfrak a-m)}\T_{m+k}(\mathfrak a\cdot\mathfrak a').
\]
For inhomogeneous forms the formula applies term by term. In particular \(\mathsf P^2=\mathsf P\), all the operators \eqref{eq:integral} lie in the corner of \(\mathsf P\), and \(\mathsf P\) commutes with \(d+\vartheta\wedge\).
\end{lemma}
\begin{proof}
The inverse in \eqref{eq:column} makes composition agree with concatenation. Let \(b'_i,h'\) be the prefixes and total element of a second list \(\boldsymbol g'\). In the coordinates of the first path the new labels are \(hb'_i o\), and the final path is \((hh')^{-1}F_{T+T'}x\). By invariance of \(\vartheta\), the two factors \(\Phi\) multiply to the factor for the concatenated path. After summation over the intermediate partition, the labels, the total element and all other factors and restrictions depend on \(g_m,g'_0\) only through their product. By Fubini's theorem and \(p*p=p\), the adjacent increments \(g_m,g'_0\) combine into \(g_mg'_0\), giving the list
\[
                   (g_0,\ldots,g_{m-1},\,g_mg'_0,\,g'_1,\ldots,g'_k).
\]
The \(k\) fibre differentials of the second integral cross the first coefficient form and the \(m\) fibre differentials of the first integral. This gives the sign \((-1)^{k(\deg\mathfrak a-m)}\). On the face \(u_i=0\) the label \(b_i o\) disappears and the same argument combines \(g_{i-1},g_i\). Taking either list to have length zero and coefficient \(1\) gives the corner identities. Invariance of \(\vartheta\) gives the commutation with \(d+\vartheta\wedge\).
\end{proof}

\subsection{The cutoff and the kernel identities}

An odd operator \(\mathsf Q\) in the corner of \(\mathsf P\) gives a solution of \eqref{eq:relations} by
\[
                     R=\mathsf P-\mathsf Q^2,\qquad S=\mathsf QR.
\]
The two parametrix remainders in the index construction are the restrictions of \(R\) to the even and odd summands. We seek \(\mathsf Q\) such that \(R\) vanishes for \(T<2\). On the support of this kernel the last unit interval then lies entirely in the appended path, so the column path in \eqref{eq:column} is independent of the initial jump times.

We put \(\mathsf D=\mathsf P(d+\vartheta\wedge)\). By \Cref{lem:concat} and \eqref{eq:transgress}, \(\mathsf D^2=\mathsf P\,\Omega\wedge\). We solve the formal equation \(\mathsf Q^2=\mathsf P\) before inserting the cutoff. Since a boundary face deletes an interval, the equations for the coefficient forms couple lists of different lengths. We combine them in a quadratic equation for a generating series of words. The cutoff introduces the error in \eqref{eq:cutoff}.

\Needspace{13\baselineskip}
\begin{proposition}\label[proposition]{prop:algebra}
In the free graded-commutative algebra in which \(\mathfrak y_i\) has degree one and \(\Omega_i\) has degree two, there are polynomials \(w_m\), \(m\ge1\), with the following properties. Each \(w_m\) has degree at most \(m+1\) and parity \(m-1\), and the sum of the absolute values of its coefficients is at most \(C^m\). For a smooth cutoff \(0\le\chi\le1\) equal to one on \([0,2]\) and zero on \([3,\infty)\), set
\[
                      \mathsf Q=\mathsf D+\T(\chi(T)w),\qquad w_0=0.
\]
Then \(\mathsf Q^2-\mathsf P=\T(c)\), where \(c_0=0\) and
\begin{equation}\label{eq:cutoff}
 c_m=(-1)^m d\chi(T)\wedge w_m+
       \sum_{i=1}^{m-1}(-1)^{m-i}
       \big(\chi(t_i)\chi(T-t_i)-\chi(T)\big)\,w_i\cdot w_{m-i}.
\end{equation}
Here the dot denotes unsigned concatenation as in \Cref{lem:concat}. In particular the support of \(c\) is contained in \(2\le T\le6\).
\end{proposition}

\begin{proof}
We work in the free associative algebra on letters \(\mathbf h,\mathbf y,\mathbf o\), completed in the number of intervals. The letters \(\mathbf h,\mathbf y\) are one interval with coefficient \(1\) and \(\mathfrak y_1\), respectively, and \(\mathbf o\) is the curvature on a list of length zero. An occurrence of \(\mathbf o\) after \(i\) intervals represents \(\Omega_i\). The unit is the identity of the \(\mathsf P\)-corner. The parity of a word is its form degree minus its number of intervals modulo two, so only \(\mathbf h\) is odd.

We evaluate products of words by \Cref{lem:concat}.

The graded commutator with \(\mathsf D\) is represented on words by the odd derivation
\begin{equation}\label{eq:derivation}
           \partial \mathbf h=\mathbf y-1,\qquad \partial \mathbf y=[\mathbf o,\mathbf h],\qquad \partial \mathbf o=0.
\end{equation}
To verify this, for \(m\) integrations we use
\[
       d\int_m\omega=(-1)^m\left(\int_m d\omega-\int_{\partial}\omega\right).
\]
By \eqref{eq:transgress} the interior term on a coefficient \(\mathfrak a_m\) is \((-1)^m(d\mathfrak a_m-\mathfrak b\wedge \mathfrak a_m)\). For \(\mathbf h\) this gives \(\mathfrak y_1\), and the boundary at length zero contributes \(-1\) since the label disappears and \(p*p=p\). For \(\mathbf y\) the face vanishes and the interior term is \(-d\mathfrak y_1=\Omega_0-\Omega_1\). The curvature is closed. On concatenation we split \(\mathfrak b\) at the join. A zero interval deletes the corresponding \(\mathbf h\) with the graded sign of the preceding factors, and internal faces cancel by (C1). This proves the derivation rule without integrating over unbounded time.

We define an even series \(\mathbf k\) and an odd series \(\mathbf w\) by
\begin{equation}\label{eq:quadratic}
              \mathbf k=\mathbf o-1+\mathbf y\mathbf k+\mathbf h^2\mathbf k^2,\qquad \mathbf w=\mathbf h\mathbf k.
\end{equation}
Every occurrence of \(\mathbf k\) on the right increases the number of intervals, so this determines all coefficients uniquely. We put
\[
      \nabla=\partial+[\mathbf w,-],\qquad \mathbf f=\mathbf o-1+\partial \mathbf w+\mathbf w^2.
\]
The series \(\mathbf f\) is the formal error before insertion of the cutoff. We show that \(\mathbf f=0\).

By \eqref{eq:derivation}, on the three generators \(\partial^2=[\mathbf o,-]\), hence \(\nabla^2=[\mathbf f,-]\) and \(\nabla \mathbf f=0\). Since \(\partial\) is an odd derivation and \(\mathbf h\) is odd, \(\partial\mathbf w=(\mathbf y-1)\mathbf k-\mathbf h\,\partial\mathbf k\), and \([\mathbf w,\mathbf k]=\mathbf h\mathbf k\mathbf k-\mathbf k\mathbf h\mathbf k\). Hence
\[
     \mathbf h\nabla\mathbf k=\mathbf h\,\partial\mathbf k+\mathbf h^2\mathbf k^2-\mathbf h\mathbf k\mathbf h\mathbf k .
\]
Substituting \(\mathbf o-1=\mathbf k-\mathbf y\mathbf k-\mathbf h^2\mathbf k^2\) from \eqref{eq:quadratic} into the definition of \(\mathbf f\) gives
\[
   \mathbf f=\mathbf k-\mathbf y\mathbf k-\mathbf h^2\mathbf k^2+(\mathbf y-1)\mathbf k-\mathbf h\,\partial\mathbf k+\mathbf h\mathbf k\mathbf h\mathbf k=-\mathbf h\nabla\mathbf k .
\]
Applying \(\nabla\) and using \(\nabla\mathbf f=0\) and \(\nabla^2\mathbf k=[\mathbf f,\mathbf k]\) gives
\[
       (\nabla \mathbf h)\nabla \mathbf k=\mathbf h[\mathbf f,\mathbf k].
\]
Here \(\nabla\mathbf h=\mathbf y-1+\mathbf w\mathbf h+\mathbf h\mathbf w\) has component \(-1\) in length zero. If the first nonzero component of \(\nabla \mathbf k\) has length \(m_0\), the left side therefore has component \(-(\nabla \mathbf k)_{m_0}\) in length \(m_0\). Since \(\mathbf f=-\mathbf h\nabla\mathbf k\) starts in length at least \(m_0+1\), the right side starts in length at least \(m_0+2\). Thus \(\nabla \mathbf k=0\) and \(\mathbf f=0\).

We take \(w_m\) to be the coefficient of \(\mathbf w\) in length \(m\). For example \(w_1=\Omega_1-1\) and \(w_2=-\mathfrak y_2(\Omega_2-1)\). By \eqref{eq:quadratic} the degree of \(\mathbf k_m\) is at most \(m+2\), so that of \(w_m\) is at most \(m+1\). Its parity follows from that of \(\mathbf w\). The sum of absolute coefficients of \(\mathbf k_m\) is bounded by the coefficient of \(x^m\) in the solution \(\mathfrak g\) of
\[
                        \mathfrak g=2+x\mathfrak g+x^2\mathfrak g^2
\]
analytic at zero. This gives the exponential bound.

Every face preserves total time. Inserting \(\chi\) thus leaves the two terms in \eqref{eq:cutoff}. Both vanish for \(T\le2\). The derivative vanishes for \(T\ge3\), and the product of cutoffs vanishes for \(T\ge6\).
\end{proof}

To sum over the number of intervals, we need an exterior product estimate that retains the factorial gain from the volume of the time simplex.

\begin{lemma}\label[lemma]{lem:exterior}
Let \(k\) be a positive even integer, and let \(\mathfrak q_1,\ldots,\mathfrak q_{k/2}\) be alternating bilinear forms on a real Hilbert space, each of Hilbert--Schmidt norm at most one. Then for all vectors \(\Xi_1,\ldots,\Xi_k\)
\begin{equation}\label{eq:exterior}
  |(\mathfrak q_1\wedge\cdots\wedge \mathfrak q_{k/2})(\Xi_1,\ldots,\Xi_k)|
          \le (e\sqrt k)^{k/2}\prod_i\|\Xi_i\|.
\end{equation}
\end{lemma}
\begin{proof}
If \(\mathfrak q_1=\cdots=\mathfrak q_{k/2}=\mathfrak q\), the finite-dimensional estimate~\cite[(6.6)]{Bass} and the arithmetic mean bound for the singular values following it show that the Pfaffian of the matrix \((\mathfrak q(\Xi_i,\Xi_{i'}))\) is at most \(k^{-k/4}\prod_i\|\Xi_i\|\). The value of \(\mathfrak q^{\wedge k/2}\) on \(\Xi_1,\ldots,\Xi_k\) is \((k/2)!\) times this Pfaffian, and \((k/2)!\le(k/2)^{k/2}\). In general, polarization gives
\[
   \mathfrak q_1\wedge\cdots\wedge \mathfrak q_{k/2}=\frac1{(k/2)!}\sum_{\emptyset\ne F\subseteq\{1,\ldots,k/2\}}(-1)^{k/2-|F|}\Big(\sum_{i\in F}\mathfrak q_i\Big)^{\wedge k/2}.
\]
Here \(\sum_{i\in F}\mathfrak q_i\) has Hilbert--Schmidt norm at most \(|F|\), and
\[
   \frac1{(k/2)!}\sum_F|F|^{k/2}\le \frac{2^{k/2}(k/2)^{k/2}}{(k/2)!}\le(2e)^{k/2}.
\]
This gives \eqref{eq:exterior}. In particular, if we only know that the entries on \(k\) coordinates are bounded, each Hilbert--Schmidt norm is \(O(k)\), and the bound becomes \(C^k k^{3k/4}\).
\end{proof}

\begin{proposition}\label[proposition]{prop:remainders}
The operators \(R=-\T(c)\) and \(S=\mathsf QR\) are kernels supported on lists of total time between \(2\) and \(9\). After factoring out \(\Phi\) and \(W_m(E)\) in \eqref{eq:integral}, their coefficient forms in length \(m\) have degree at most \(m+3\). They are sums of products of the forms in \eqref{eq:transgress} and cutoff factors, with at most one covariant derivative in the initial jump coordinates \(a_i\). They satisfy \eqref{eq:relations} on test forms. When \(\vartheta=0\), we have
\begin{equation}\label{eq:constant}
              S=0,\qquad R=\mathsf J_\infty\mathsf B_\infty,\qquad \mathsf B_\infty\mathsf J_\infty=p,\qquad p\mathsf B_\infty=\mathsf B_\infty,
\end{equation}
where \(\mathsf B_\infty f\) is the constant value of \(Rf\).
\end{proposition}

\begin{proof}
On the support of \(c\), the pullback of the input depends only on \(t_1,\ldots,t_m\). Since \(\mathsf P R=R\) and \(\mathsf P\) commutes with \(d+\vartheta\wedge\) by \Cref{lem:concat}, we compute \(\mathsf DR\) by integrating the coefficient of \(dt_1\wedge\cdots\wedge dt_m\) with the fibre differentials first and applying \(d_x+\vartheta(x)\wedge\) to the resulting form in the \(a_i\). No derivative of the input is needed. The other part of \(\mathsf QR\) is a concatenation with at most three more units of time. The bound on the degree follows from \eqref{eq:cutoff}, which has degree at most \(m+2\).

To justify the operator calculation, we choose a smooth nondecreasing map which is \(-1\) on \((-\infty,-1]\) and is the identity beyond the indicated neighbourhood of \(-1\), and we apply it to every terminal jump time \(v-T\), including the join between the initial and appended intervals. This does not change the pullback of the test form. It gives a smooth formula as a jump passes the left endpoint, so derivatives can be taken without moving integration boundaries.

The exterior product estimate in \Cref{lem:exterior} bounds a coefficient of a product of two-forms with bounded entries on \(k\) coordinates by \(C^k k^{3k/4}\). For one-forms the corresponding determinant bound is \(C^k k^{k/2}\). Choosing their respective coordinates costs at most an exponential factor. The input has bounded degree, so its pullback introduces at most a fixed power of \(1+m_x+m\) besides the exponential bound for the test form. Fixed order derivatives cost only a further polynomial and a change of constants. By \eqref{eq:productbound} and \eqref{eq:density} we have \(\sum_E\|W_m(E)\|_0\le\|p\|_0^{m+1}\). The simplex \(T\le9\) has volume \(9^m/m!\). Hence for each derivative order a summable majorant is
\[
             C^{m_x+m+1}(1+m_x+m)^{C'}\,\frac{(1+m)^{3m/4}}{m!}.
\]
Integration removes \(m\) differentials, keeping the output degree bounded. Restrictions to faces agree by (C1) and (C2). The same estimate for any fixed concatenation uses the corresponding bound on total time, with the triangular change from interval lengths to the time coordinates \(t_i\) having determinant one. These estimates justify integration and composition in norm. Stokes' formula follows also by applying continuous linear functionals on \(\cD\). Now \(R=\mathsf P-\mathsf Q^2\) and \(S=\mathsf QR\) give \eqref{eq:relations}.

For the zero connection all \(w_m\) are constants or zero. Hence the output of \(R\) is a constant zero-form, say \(\mathsf J_\infty\mathsf B_\infty f\). Both differentiation and the integral part of \(\mathsf Q\) annihilate such forms, the latter for lack of integration differentials. On a constant input only the \(m=1\) term containing \(d\chi\) contributes to \(R\). Since \(w_1=-1\) and \(-\int_0^\infty d\chi=1\), this gives \(R\mathsf J_\infty=\mathsf J_\infty p\). Since \(\mathsf P R=R\) and \(\mathsf P\mathsf J_\infty=\mathsf J_\infty p\), this also gives \(p\mathsf B_\infty=\mathsf B_\infty\).
\end{proof}

We now express the two operators as measure kernels. For a fixed path and output monomial we expand the input in differential monomials and push the time integrals forward by \eqref{eq:column}, combining adjacent equal labels before taking coordinates. The times at which a jump coincides with the moving endpoint form a null set. Each row is a countable sum of \(\cD\)-valued measures \(W_m(E)\rho_{m,E}\), where \(\rho_{m,E}\) is a scalar measure from \eqref{eq:integral}. The group variables have been integrated into \(L^1\) densities and scalar parts.

\Needspace{7\baselineskip}
\begin{definition}\label{def:rows}
The row \((x,I)\) consists of a path \(x\) in reduced form and the increasing monomial \(da_I\) in its jump coordinates. A column \((y,I')\) is defined in the same way. We call the column monomial the \emph{terminal monomial}. The \emph{row variation} of a kernel is the supremum of the total variations of its rows in the norm of \(\cD\). Its \emph{part} on a measurable set of increments and time coordinates is obtained by restricting the integrals in \eqref{eq:integral} to that set before pushforward.
\end{definition}

\section{Concentration and parallel transport}\label{sec:connection}

At \(\tau=1\) the label of each path must have uniformly bounded support, although the path may visit arbitrarily many vertices. We smooth \(u\mapsto\delta_{x(u)}\) in time and retain only vertices whose neighbourhoods carry most of the mass. These vertices lie in a ball of bounded radius. The connection will suppress terms for which the concentration is too low or the resulting measures are far apart.

Write \(\Ball(x,r)\) for the closed ball of radius \(r\) about \(x\) in \(X\). Transitivity gives a uniform bound on the degrees of the vertices of \(X\), hence
\begin{equation}\label{eq:growth}
                    \log|\Ball(x,r)|\le C_X r\qquad(r\ge1).
\end{equation}
We use the scores of~\cite[(4.2)]{Bass}.

\begin{definition}\label{def:score}
Let \(P\) be a finitely supported probability measure on \(X\) and \(r\ge1\). The \emph{score} of a point \(y\in X\) is
\[
 E_y(P)=\sum_{\xi\in X} P_\xi\,\psi_r(d_X(\xi,y)),\qquad \psi_r(v)=\min\{1,(2-v/r)_+\},
\]
the \emph{maximal score} is \(q_r(P)=\max_y E_y(P)\), and we put \(\mathcal C_r(P)=(q_r(P)-0.80)_+\).
\end{definition}

We take a smooth even probability density \(\varphi\) supported in \([-1,1]\), the square of a smooth function, so that \(\int_{\varphi>0}(\varphi')^2/\varphi<\infty\). For a large integer \(L\) and \(n\) sufficiently large we put
\[
       r=L^2,\qquad \delta_j=2^{j-1}L/n,\qquad
       j_*=\max\{j:\delta_j\le 1/32\}.
\]
We write \(\varphi_j(u)=\delta_j^{-1}\varphi(u/\delta_j)\). On the path we set \(P_0(u)=\delta_{x(u)}\) and \(P_j=\varphi_j*P_{j-1}\), and we differentiate only the smoothed probabilities.

At the last scale we take \(\mathcal B_{j_*}\) to be the ordinary inner product and define
\[
      Y_{j_*}(u)=\Pi(P_{j_*}(u)),\qquad
      \Pi_y(P)=\frac{f_*(E_y(P))^2}
                         {\big\langle\sum_{y'}f_*(E_{y'}(P))^2\big\rangle}.
\]
Here \(0\le f_*\le1\) is smooth, zero below \(0.58\) and one above \(0.69\), and \(\langle v\rangle\) denotes a smooth positive function of \(v\ge0\) which is at least \(v\) and equal to \(v\) for \(v\ge1\). Since \(\delta_{j_*}>1/64\), the derivative \(\|P_{j_*}'\|_1\) is bounded by an absolute constant. We choose \(0<\rho<1/32\), independently of \(L,n\), so that every score and its maximum vary by less than \(0.01\) over distance \(2\rho\). We write \(\varphi_{j_*+1}\) for the density at scale \(\delta_{j_*+1}=\rho\), and put
\begin{equation}\label{eq:position}
 q(x)=q_r(P_{j_*}(-1/2)),\qquad
 \pi(x)=(\varphi_{j_*+1}*Y_{j_*})(-1/2).
\end{equation}
If \(q(x)>0.70\), the average defining \(\pi(x)\) consists of probabilities. Each point in its support has score greater than \(0.57\) at the midpoint. The open \(2r\)-balls about any two such points each carry more than half the mass of \(P_{j_*}(-1/2)\), so they intersect. Thus the support has at most \(N_r=|\Ball(o,\lceil4r\rceil)|\) elements.

To make parallel transport detect low scores, we need a sum over scales that telescopes. The bilinear form in the next proposition gives the required difference between two successive averages of \(\mathcal C_r\). For a Borel probability measure on the set of probabilities supported in a fixed finite subset of \(X\), we write a bar for the average with respect to it, so that \(\bar P\), \(\bar Y\) and \(\overline{\mathcal C_r(P)}\) denote the averages of \(P\), \(Y(P)\) and \(\mathcal C_r(P)\).

\begin{proposition}\label[proposition]{prop:pairing}
Let \(r\ge1\) and \(0<\epsilon\le10^{-3}\). There are a countable \(G\)-set \(\mathcal L\), a \(G\)-equivariant map \(P\mapsto Y(P)\) from finitely supported probabilities on \(X\) to finitely supported nonnegative vectors on \(\mathcal L\) of total mass at most two, and a \(G\)-invariant symmetric bilinear form \(\mathcal B\) on the space of finitely supported real functions on \(\mathcal L\). The entries of \(\mathcal B\) are bounded by one in absolute value, and the following properties hold.
\begin{enumerate}
\item On probabilities supported in a fixed finite set, \(Y\) is smooth and takes values in vectors supported in a fixed finite subset of \(\mathcal L\).
\item For every average as above,
\begin{equation}\label{eq:spatial}
 \overline{\mathcal B(Y,Y)}-\mathcal B(\bar Y,\bar Y)
          \ge \overline{\mathcal C_r(P)}-\mathcal C_r(\bar P)-4\epsilon .
\end{equation}
\item In a direction \(\delta_\xi-\delta_{\xi'}\) the zero coordinates of \(Y\) have zero derivative and
\begin{equation}\label{eq:fisher}
 \left(\sum_{\omega\in\mathcal L,\,Y_\omega>0}\frac{|\dot Y_\omega|^2}{Y_\omega}\right)^{1/2}
          \le C_X\,d_X(\xi,\xi')/\epsilon .
\end{equation}
\item For fixed \(r\), each derivative of fixed order in directions of \(\ell^1\)-norm at most one has \(\ell^1\)-norm bounded by a polynomial in \(1/\epsilon\), uniformly in the support of \(P\).
\end{enumerate}
\end{proposition}

The first derivative bound \eqref{eq:fisher} is uniform in \(r\). At the last scale \(\Pi(P)\) satisfies the same bound with a constant depending on \(r\), by the square in the numerator and the bound on the number of nonzero terms in the denominator. For \(1\le j<j_*\) we put \(Y_j(u)=Y(P_j(u))\) and let \(\mathcal B_j\) be the form of \Cref{prop:pairing} with \(\epsilon=\epsilon_j=\epsilon_*/(j+1)^2\), where \(0<\epsilon_*\le10^{-3}\).

Let \(\sigma_{j_*+1}\) be the point mass at \(-1/2\), and successively set \(\sigma_j=\varphi_{j+1}*\sigma_{j+1}\) for \(j=j_*,\ldots,1\). At scale \(j\) we take \(u_0\) with law \(\sigma_{j+1}\) and, conditionally on \(u_0\), independent \(u,v\) with density \(\varphi_{j+1}(u_0-\cdot)\). All intervals needed for these convolutions are interior to \((-1,0)\), since \(\rho+\sum_{j=1}^{j_*}\delta_j<1/8\).

The intermediate scales will control the loss of concentration. At the last scale, the variance controls the motion of \(\pi\). With the integral from \(v\) to \(u\) oriented, we define
\begin{equation}\label{eq:alpha}
 \begin{aligned}
 A_j&=-\mathbb E\,\mathcal B_j\left(\int_v^u dY_j(w)\dd w,\ Y_j(u)\right),\\
 \vartheta&=\tau\left(n\sum_{j=1}^{j_*-1} A_j+n^{1+\nu} A_{j_*}\right),
       \qquad 0\le\tau\le1,
 \end{aligned}
\end{equation}
where \(\mathbb E\) is the expectation over \(u_0,u,v\) and \(0<\nu<1/2\) is fixed. The exterior differential is taken with respect to the jump times of the path. In particular \(\vartheta\) is invariant under translation by \(G\).

\begin{proposition}\label[proposition]{prop:transport}
For \(2\le T\le9\), let \(x'=F_Tx=hy\). The factor \(\Phi\) in \eqref{eq:parallel} satisfies
\begin{equation}\label{eq:transport}
 \begin{aligned}
   \log \Phi\le\tau\bigg(&C\epsilon_* n+\frac{2(V(x)+\Delta)}L\\
       &-c_0 n\,\one_{\{\min(q(x),q(x'))\le0.72\}}
        -c_1 n^{1+\nu}\|\pi(x)-\pi(x')\|_2^2\bigg),
 \end{aligned}
\end{equation}
where \(c_0=\rho/5\) and \(c_1>0\) depends only on \(\varphi\) and \(\rho\). For \(0\le T<2\) the bound with the two positive terms holds.
\end{proposition}
\begin{proof}
Along the moving path \(dY_j(w)(\partial_s)=Y_j'(w)\). Integrating in \(w\) and using conditional independence gives
\[
 -A_j(\partial_s)=\mathbb E_{u_0}\left[
  \mathbb E_{u\mid u_0}\mathcal B_j(Y_j(u),Y_j(u))
     -\mathcal B_j(\mathbb E_{u\mid u_0}Y_j(u),\mathbb E_{u\mid u_0}Y_j(u))\right].
\]
For \(j<j_*\) and fixed \(u_0\), the conditional law of \(u\) is an average over the probabilities \(P_j(u)\), all supported in the finite set of labels of the path, and \(\mathbb E_{u\mid u_0}P_j(u)=(\varphi_{j+1}*P_j)(u_0)=P_{j+1}(u_0)\). Thus \eqref{eq:spatial} gives
\[
 -A_j(\partial_s)\ge\mathbb E_{u_0}\left[\mathbb E_{u\mid u_0}\mathcal C_r(P_j(u))-\mathcal C_r(P_{j+1}(u_0))\right]-4\epsilon_j
 =\int\mathcal C_r(P_j)\dd\sigma_j-\int\mathcal C_r(P_{j+1})\dd\sigma_{j+1}-4\epsilon_j,
\]
since \(u\) has law \(\sigma_j=\varphi_{j+1}*\sigma_{j+1}\). The intermediate averages cancel on summing over \(j<j_*\). Expressing the two remaining averages in terms of \(1/5-\mathcal C_r\) gives
\begin{equation}\label{eq:telescope}
 -\sum_{j<j_*}A_j(\partial_s)\ge
 \int(1/5-\mathcal C_r(P_{j_*}))\dd\sigma_{j_*}
 -\int(1-q_r(P_1))\dd\sigma_1-4\sum_{j<j_*}\epsilon_j ,
\end{equation}
where we used \(1/5-\mathcal C_r(P_1)\le1-q_r(P_1)\).

For the second integral in \eqref{eq:telescope}, we use the score at the point \(x(u)\) on the translated path. The Lipschitz bound for \(\psi_r\) gives
\[
          1-q_r(P_1(u))\le r^{-1}\operatorname{Var}_{[u-\delta_1,u+\delta_1]}(x) ,
\]
the variation being taken on the concatenated path. Integrating first over \(s\in[0,T]\), each jump is counted for at most \(2\delta_1\) units of time. Averaging with \(\sigma_1\) and multiplying by \(n\) gives the loss \(2(V(x)+\Delta)/L\). The first integrand is nonnegative. If either endpoint has \(q\le0.72\), throughout the adjacent interval of length \(\rho\) all scores sampled by \(\sigma_{j_*}\) are below \(0.80\). This yields the term \(c_0 n\).

On the absolute time interval we set \(\pi_s=(\varphi_{j_*+1}*Y_{j_*})(s-1/2)\). Since \(\int\varphi_{j_*+1}'=0\), we subtract the mean \(\pi_s\) before applying the Cauchy--Schwarz inequality to the derivative. This gives
\[
 \|\tfrac{d}{ds}\pi_s\|_2^2\le
 \left(\int_{\varphi_{j_*+1}>0}\frac{|\varphi_{j_*+1}'|^2}{\varphi_{j_*+1}}\right)
                  (-A_{j_*}(\partial_s)).
\]
Integrating in \(s\), and using \(\pi_0=\pi(x)\), \(\pi_T=\pi(x')\) and \(T\le9\), gives the last term of \eqref{eq:transport}. Finally \(\sum_j\epsilon_j\le C\epsilon_*\), which proves the proposition.
\end{proof}

\begin{proof}[Proof of \Cref{prop:pairing}]
The same intersection argument as for \eqref{eq:position} shows that points \(y\) with \(E_y>0.55\) are pairwise at distance less than \(4r\)~\cite[Lemma~4.3]{Bass}. There are at most \(\exp(C_Xr)\) such points by \eqref{eq:growth}. The same bound holds for the size of a ball of radius \(6r\) after increasing \(C_X\). We put \(\lambda_\epsilon=C_X r/\epsilon\), with the constant sufficiently large.

For thresholds \(b_{-}<b_{\circ}<b_{+}\), let \(f\) be a smooth function with values in \([0,1]\), zero below \(b_{-}\) and one above \(b_{\circ}\). We normalize the weights
\[
                 f(E_y)^2\exp(\lambda_\epsilon(E_y-b_{+})),\qquad y\in X,
\]
together with one additional weight equal to one, and then omit the additional coordinate. The thresholds \((0.70,0.75,0.80)\) and \((0.55,0.60,0.65)\) define vectors \(\mathbf u\) and \(\mathbf d\) on \(X\), respectively. We have
\begin{equation}\label{eq:entropy}
 \sum_y \mathbf u_y(E_y-0.80)\ge\mathcal C_r(P)-\epsilon,\qquad
 \sum_y \mathbf d_y\ge1-\epsilon\quad\text{if }\mathbf u\ne0 .
\end{equation}
For the first inequality, the logarithm of the normalizing sum is at least \(\lambda_\epsilon\mathcal C_r(P)\). It equals the entropy of the normalized weights plus the mean logarithm of the original weights. The entropy is at most the logarithm of the number of choices, and \(2\log f\le0\) on the active coordinates. For the second inequality a single score above \(0.70\) suffices.

The bound \eqref{eq:fisher} for \(\mathbf u\) and \(\mathbf d\) is the computation (4.16)--(4.18) in the proof of~\cite[Lemma~4.4]{Bass}, with the parameter \(N\) of~\cite[(4.11)]{Bass} replaced by \(\lambda_\epsilon\). It gives the bound \(C(1+\lambda_\epsilon)d_X(\xi,\xi')/r\), since \(|\dot E_y|\le d_X(\xi,\xi')/r\), the cutoff derivatives vanish unless \(E_y-b_{+}\le-0.05\), and \(e^{-0.05\lambda_\epsilon}\) absorbs the number of points \(y\) with \(E_y>0.55\).

\medskip
\noindent\emph{Simultaneous approximation of the scores.}
For each \(y'\in X\) we put \(F_{y'}=\Ball(y',4r)\) and \(F'_{y'}=\Ball(y',6r)\cup\{*\}\). Let \(\mathsf M\) be the matrix \(\mathsf M_{y\xi}=\psi_r(d_X(y,\xi))\) on \(F_{y'}\times F'_{y'}\), with zero column at \(*\), and let \(\mathbf e=(E_y(P))_{y\in F_{y'}}\). We define \(\varpi_{y'}\) to be the minimizer on the probability simplex of \(F'_{y'}\) of
\[
 \operatorname{smax}(\mathsf M\varpi-\mathbf e)+\lambda_\epsilon^{-1}\sum_\xi \varpi_\xi\log \varpi_\xi,\qquad
 \operatorname{smax}(v)=\lambda_\epsilon^{-1}\log\sum_{y\in F_{y'},\,\sigma=\pm1} e^{\lambda_\epsilon\sigma v_y}.
\]
The entropy term gives a unique minimizer with all entries positive. Moving the mass of \(P\) outside \(\Ball(y',6r)\) to \(*\) gives a competitor with \(\mathsf M\varpi=\mathbf e\). Since \(\operatorname{smax}(v)\ge\|v\|_\infty\), \(\operatorname{smax}(0)=\lambda_\epsilon^{-1}\log(2|F_{y'}|)\) and the entropy term is at least \(-\lambda_\epsilon^{-1}\log|F'_{y'}|\), we obtain
\begin{equation}\label{eq:score}
   \|\mathsf M\varpi_{y'}-\mathbf e\|_\infty
          \le\lambda_\epsilon^{-1}\big(\log(2|F_{y'}|)+\log|F'_{y'}|\big)\le\epsilon .
\end{equation}
The Hessian \(\mathcal Q=\operatorname{smax}''(\mathsf M\varpi_{y'}-\mathbf e)\) satisfies \(0\le\mathcal Q(w,w)\le\lambda_\epsilon\|w\|_\infty^2\), since this quadratic form is \(\lambda_\epsilon\) times a variance of signed coordinates. The Hessian of the objective is positive definite on the tangent space, so \(\varpi=\varpi_{y'}\) depends smoothly on \(\mathbf e\). Pairing the derivative of the critical point equation with \(\dot \varpi\) gives
\[
      \mathcal Q(\mathsf M\dot \varpi,\mathsf M\dot \varpi)+\lambda_\epsilon^{-1}\sum_\xi\dot \varpi_\xi^2/\varpi_\xi
                                =\mathcal Q(\mathsf M\dot \varpi,\dot{\mathbf e}).
\]
Completing the square in \(\mathcal Q\) gives the estimate uniform in the radius
\begin{equation}\label{eq:scoreder}
       \left(\sum_\xi\dot \varpi_\xi^2/\varpi_\xi\right)^{1/2}
        \le \tfrac{\lambda_\epsilon}{2}\|\dot{\mathbf e}\|_\infty
        \le C_X d_X(\xi',\xi'')/\epsilon
\end{equation}
in a direction \(\delta_{\xi'}-\delta_{\xi''}\).

For higher derivatives we write the equation as \(\mathsf M^*\operatorname{smax}'(\mathsf M\varpi-\mathbf e)+\lambda_\epsilon^{-1}\log \varpi=c\one\). Each mixed derivative \(\partial^{(k)}\varpi\) of \(\varpi\) of order \(k\) has zero sum and satisfies
\[
            \mathsf M^*\mathcal Q\mathsf M\,\partial^{(k)}\varpi+\lambda_\epsilon^{-1}\partial^{(k)}\varpi/\varpi=c'\one+\mathcal N,
\]
where \(\mathcal N\) collects the terms with derivatives of lower order. For unit input directions these terms are polynomially bounded in \(\lambda_\epsilon\) if the lower order relative derivatives are. Indeed the derivatives of the logarithm involve products of these relative derivatives, and the derivatives of \(\operatorname{smax}\) follow by differentiating normalized exponential weights. Pairing first with \(\partial^{(k)}\varpi\) and using \(\|\partial^{(k)}\varpi\|_1^2\le\sum_\xi (\partial^{(k)}\varpi_\xi)^2/\varpi_\xi\) gives \(\|\partial^{(k)}\varpi\|_1\le\lambda_\epsilon\|\mathcal N\|_\infty\). Pairing with \(\varpi\) bounds \(c'\), and substitution bounds \(\partial^{(k)}\varpi/\varpi\). This proves the assertion by induction starting at order one. The corresponding absolute derivative bounds for \(\mathbf u,\mathbf d\) follow from the exponential decay in the cutoff interval and differentiation of the normalized weights elsewhere. For fixed \(r\) the number of points with nonzero weight is uniformly bounded.

\medskip
\noindent\emph{The pairing.}
We put \(Y=\mathbf u\oplus(\mathbf d_{y'}\varpi_{y',\xi})_{y',\xi}\), so that \(\mathcal L=X\sqcup\{(y',\xi):\xi\in F'_{y'}\}\). The form \(\mathcal B\) has zero diagonal blocks and off-diagonal block \(\one_{\{y\in F_{y'}\}}\mathsf M_{y\xi}/2\) and its transpose. All choices commute with graph automorphisms, by uniqueness of the minimizer. The mass bound is immediate, and \eqref{eq:scoreder} gives \eqref{eq:fisher} since \(\sum_\xi\dot \varpi_{y',\xi}=0\) cancels the mixed term. By definition,
\[
   \mathcal B(Y,Y)=\sum_y\mathbf u_y
       \sum_{y':\,y\in F_{y'}}\mathbf d_{y'}(\mathsf M\varpi_{y'})_y .
\]
The inner sum is at most \(E_y(P)+\epsilon\) by \eqref{eq:score} and \(\sum_{y'}\mathbf d_{y'}\le1\). If \(\mathbf u_y>0\), then \(y\in F_{y'}\) whenever \(\mathbf d_{y'}>0\), since \(d_X(y,y')<4r\). In this case \eqref{eq:score} and \eqref{eq:entropy} bound the inner sum below by \((1-\epsilon)(E_y(P)-\epsilon)\ge E_y(P)-2\epsilon\).

By \eqref{eq:entropy}, this lower bound and \(\sum_y\mathbf u_y\le1\) give
\[
   \mathcal B(Y,Y)\ge \mathcal C_r(P)+0.80\sum_y\mathbf u_y-3\epsilon .
\]
The inner sum is linear in the second block of \(Y\). Its upper bound and the linearity of \(E_y\) give
\[
   \mathcal B(\bar Y,\bar Y)
      \le\sum_y\bar{\mathbf u}_y E_y(\bar P)+\epsilon
      \le\mathcal C_r(\bar P)+0.80\sum_y\bar{\mathbf u}_y+\epsilon .
\]
Averaging the first inequality and subtracting the second gives \eqref{eq:spatial}, as in~\cite[(4.9)]{Bass}.
\end{proof}

\section{Weighted estimates for the kernels}\label{sec:bounds}

We denote the time coordinates \(a_i,t_i\) by \(v_i\), using disjoint index sets. The junction at time zero is fixed. For each such coordinate other than \(T\) we put
\[
 \mathfrak j_i=\delta_{x(v_i-)}-\delta_{x(v_i+)},\qquad
 \ell_i=1+d_X(x(v_i-),x(v_i+)).
\]
For the last coordinate \(T\) we put \(\mathfrak j_i=0\) and \(\ell_i=1\). Although it carries no jump, this coordinate contributes to the pullback at the moving endpoint in \eqref{eq:transgress}.

To estimate products of curvature forms we separate the integration in the time variables from the derivatives in the jump variables.

\begin{definition}\label{def:timekernel}
For \(1\le j\le j_*\), the \emph{time kernel} of the \(j\)-th scale is
\begin{equation}\label{eq:timekernel}
   \mathfrak K_j(w,u)=\iint \one_{[v,u]}(w)\,\varphi_{j+1}(u_0-u)\,\varphi_{j+1}(u_0-v)\dd v\dd\sigma_{j+1}(u_0),
\end{equation}
where \(\one_{[v,u]}\) is the oriented indicator of the interval from \(v\) to \(u\).
\end{definition}

\begin{lemma}\label[lemma]{lem:regularity}
The forms \(\vartheta\) of \eqref{eq:alpha} satisfy \Cref{cond:reg}. Each coordinate derivative of fixed order has a polynomial bound in \(n\), uniformly in the number of time coordinates. Moreover
\begin{equation}\label{eq:beta}
          |(\mathfrak b_s)_i|\le C_L n^{1+\nu},\qquad
          |(\mathfrak y_j)_i|\le C_L n^{1+\nu}u_j .
\end{equation}
\end{lemma}
\begin{proof}
At a fixed translation time we use absolute coordinates for the argument \(u\) of \(P_j\). Then
\begin{equation}\label{eq:jump}
        \partial_{v_i}P_j(u)=(\varphi_j*\cdots*\varphi_1)(u-v_i)\,\mathfrak j_i .
\end{equation}
The convolution has support of radius at most \(2\delta_j\) and supremum at most \(C/\delta_j\). At a collision the jump vectors add, and equal neighbouring labels give zero jump vector, so the formula respects the identifications of paths. The higher derivative bounds follow from \Cref{prop:pairing} and differentiation of the convolution densities, whose smallest scale is \(L/n\). In estimates independent of labels we use \(\|\mathfrak j_i\|_1\le2\). In particular
\[
 \int\|\partial_{v_i}Y_j(u)\|_1\dd u\le C_L(1+j)^C,\qquad
 \|\partial_uY_j(u)\|_1\le C_L(1+j)^C/\delta_j,
\]
and the polynomial in \(j\) can be omitted at the last scale.

Differentiating \eqref{eq:alpha} pairs \(dY_j(w)\) and \(dY_j(u)\) alternately against \(\mathfrak K_j(w,u)\) from \Cref{def:timekernel}. The kernel vanishes unless \(|w-u|\le 2\delta_{j+1}\), and its absolute value is at most

\[
               \int\varphi_{j+1}(u_0-u)\dd\sigma_{j+1}(u_0)\le C_\rho .
\]
Indeed for \(j<j_*\) the measure \(\sigma_{j+1}\) is a convolution containing \(\varphi_{j_*+1}\), and for \(j=j_*\) we use this density directly. Contraction with the velocity gives a time derivative in one factor. The width of the kernel cancels the factor \(1/\delta_j\) above since \(\delta_{j+1}/\delta_j\) is bounded. Thus the sum for \(j<j_*\) before multiplication by \(n\) is bounded by a fixed power of \(1+\log n\), and the last term before multiplication by \(n^{1+\nu}\) is bounded independently of \(n\). This proves the first inequality of \eqref{eq:beta}. Integration over an interval of length \(u_j\) proves the second.
\end{proof}

Let \(\kappa=\kappa_0/4\), where \(\kappa_0\) is as in \eqref{eq:moment}. For a positive constant \(\zeta\) we set
\begin{equation}\label{eq:diagonal}
                 \mathsf Z(x,I)=e^{\kappa V(x)}(\zeta n)^{|I|}.
\end{equation}
We conjugate the kernels after differentiation. The factor \((\zeta n)^{|I|}\) accounts for the form degree, while \(e^{\kappa V(x)}\) controls the dependence on the initial path. We estimate the row variations of the conjugated kernels and their parts in the sense of \Cref{def:rows}. The weights are at least one for sufficiently large \(n\). For finite matrices the corresponding block norm is \eqref{eq:row}.

\begin{proposition}\label[proposition]{prop:rows}
Let \(\kappa_0>0\) and \(M<\infty\), let \(c_0\) be as in \Cref{prop:transport}, and put \(\gamma=c_0/10\). There exist \(\epsilon_*,\zeta>0\), an integer \(L\), and constants \(n_0,c>0\) such that for \(n\ge n_0\) and every idempotent \(p\) with \(\|p\|_{\kappa_0}\le M\) the following bounds hold for \(\mathsf Z^{-1}R\mathsf Z\) and \(\mathsf Z^{-1}S\mathsf Z\).
\begin{enumerate}
\item For \(0\le\tau\le1\) both row variations are at most \(e^{\gamma n}\).
\item Uniformly in \(\tau\), the parts with \(m>n^2\) or \(\Delta>n^2\) have row variations at most \(e^{-cn^2}\).
\item At \(\tau=1\), with \(x'=hy\) as in \Cref{prop:transport}, the parts on which
\begin{equation}\label{eq:discard}
       \min(q(x),q(x'))\le 0.72\quad\text{or}\quad
        \|\pi(x)-\pi(x')\|_2>\tfrac12 n^{-\nu/4}
\end{equation}
have row variations at most \(e^{-(c_0-\gamma)n}\).
\end{enumerate}
These bounds apply to the absolute integrals before pushforward, hence to all measurable restrictions of the indicated parts.
\end{proposition}

The estimate for products of curvature forms uses a single family of vectors for all evaluation times. For a set \(\mathcal H\) of coordinates, \([dv_{\mathcal H}]\) extracts the coefficient of the corresponding increasing monomial.

\begin{proposition}\label[proposition]{prop:curvature}
There is a constant \(C\), independent of \(L\) and \(n\), with the following property. For every \(\delta_{\rm curv}>0\) and every sufficiently large \(L\) there is \(n_0\) such that for \(n\ge n_0\), every concatenated path, every positive even integer \(k\), every set \(\mathcal H\) of \(k\) coordinates and all times \(s_1,\ldots,s_{k/2}\),
\begin{equation}\label{eq:curvature}
  \left|[dv_{\mathcal H}]\big(\bar\Omega_{s_1}\cdots\bar\Omega_{s_{k/2}}\big)\right|
          \le (C\delta_{\rm curv} n^{3/4} k^{1/4})^k\prod_{i\in \mathcal H}\ell_i .
\end{equation}
\end{proposition}
\begin{proof}
We fix the concatenated path and use absolute time on its full interval, extending by constant labels at either end for convolution. For each \(j\) we take the Hilbert space \(L^2_j\) of functions of the time \(u\) and the label \(\omega\), with measure \(Y_j(u)_\omega\dd u\), and we set
\[
        \Xi_{ij}(u,\omega)=
        \frac{\partial_{v_i}Y_j(u)_\omega}{Y_j(u)_\omega},
\]
with value zero at zero denominator. These vectors are independent of the time \(s\) at which we evaluate \(\bar\Omega_s\). By \eqref{eq:fisher} and \eqref{eq:jump},
\[
       \|\Xi_{ij}\|\le \frac{C_X\ell_i}{\epsilon_j\sqrt{\delta_j}}
       \quad(j<j_*),\qquad
       \|\Xi_{ij_*}\|\le C_L\ell_i .
\]
The alternating form with kernel \(\mathfrak K_j\) of \eqref{eq:timekernel}, paired with \(\mathcal B_j\), represents the fixed-time part of \(dA_j\) on these vectors. Its Hilbert--Schmidt norm is at most \(C_\rho\sqrt{\delta_{j+1}}\), since its entries are bounded, the mass per time is at most two and the time support lies in a strip of width \(4\delta_{j+1}\) in a square of bounded size.

To represent the whole curvature on a direct sum, we multiply the \(j\)-th vectors for \(j<j_*\) by \(n^{1/2}(1+j)^{1/2}\delta_{j+1}^{1/4}\) and divide the corresponding kernels by \((1+j)\delta_{j+1}^{1/2}\). The sum of squares of the resulting kernel norms is bounded independently of \(L,n\), since \(\sum_j(1+j)^{-2}<\infty\). The sum of squares of the lengths of the corresponding vectors for \(i\) is at most
\[
        C_{X,\epsilon_*}n^{3/2}\ell_i^2 L^{-1/2}
                      \sum_{j\ge1}(1+j)^5\,2^{-(j-1)/2}.
\]
We multiply the last vector by \(n^{(1+\nu)/2}\), which adds at most \(C_L n^{1+\nu}\ell_i^2\). The factor \(\tau\le1\) can be included in the kernels. As \(\nu<1/2\), given \(\delta_{\rm curv}>0\) we may choose \(L\), then \(n\), so that the full vector has length at most \(\delta_{\rm curv} n^{3/4}\ell_i\). \Cref{lem:exterior} now gives \eqref{eq:curvature}.
\end{proof}

\begin{proof}[Proof of \Cref{prop:rows}]
In each kernel of length \(m\), we factor out \(\Phi\) and \(W_{\boldsymbol g}\) before pushforward and write \(\mathfrak a_m\) for the remaining coefficient form. Given \(\zeta>0\), for \(L\) and then \(n\) sufficiently large, we claim that for every set \(\mathcal H\) of coordinates with \(|\mathcal H|\le m+3\)
\begin{equation}\label{eq:coeff}
    |[dv_{\mathcal H}]\mathfrak a_m|\le C^{m+1}e^{o(n)}
         (\zeta n)^{|\mathcal H|}(1+|\mathcal H|/n)^{|\mathcal H|/4}\prod_{i\in \mathcal H}\ell_i .
\end{equation}
The constant \(C\) is independent of \(\zeta\) and \(L\). The term \(o(n)\) is uniform in the length and the row.

For a product of fixed-time curvature forms we use \Cref{prop:curvature} with \(C\delta_{\rm curv}\le\zeta\) and \(n^{3/4} k^{1/4}\le n(1+k/n)^{1/4}\). For the other part of \(\Omega_i\) in \eqref{eq:transgress}, a nonzero product of \(k_1\) factors \(dt_i\wedge\mathfrak b_{t_i}\) has distinct prescribed \(dt_i\), which we bring to the front. The determinant of the remaining one-forms is at most \((C_L n^{1+\nu}\sqrt{k_1})^{k_1}\) by \eqref{eq:beta}. Dividing by \((\zeta n)^{2k_1}(1+2k_1/n)^{k_1/2}\) bounds the ratio by
\[
                          (C_{L,\zeta} n^{\nu-1/2})^{k_1} .
\]
For \(k_1\) factors \(\mathfrak y_i\) the intervals are distinct and have total length at most nine. By \eqref{eq:beta}, Hadamard's inequality and the arithmetic-geometric mean inequality, the determinant is bounded by
\[
      (C_L n^{1+\nu}\sqrt{k_1})^{k_1}\prod_i u_i
                   \le (C_L' n^{1+\nu}/\sqrt{k_1})^{k_1} .
\]
After division by \((\zeta n)^{k_1}\) we take logarithms. Maximizing \(k_1\log(C_{L,\zeta}n^\nu/\sqrt{k_1})\) over \(k_1\ge1\) gives an upper bound of order \(n^{2\nu}\), so this factor is \(e^{o(n)}\).

Distributing coordinates among these types and expanding the words in \Cref{prop:algebra} costs at most \(C^{m+1}\). The cutoff differentials and the single derivative or multiplication by \(\vartheta\) in \(\mathsf DR\) affect only a bounded number of coordinates in each term. For a derivative of \(\Phi\) we use \eqref{eq:transgress} after dividing by \(\Phi\). A derivative of a product differentiates one factor at a time. The resulting polynomial factors in \(n,m\) are absorbed into \(e^{o(n)}C^{m+1}\) by \Cref{lem:regularity}. The separate bounds combine into \eqref{eq:coeff}, since the factors \(1+k/n\) for the various parts are at most \(1+|\mathcal H|/n\).

\medskip
\noindent\emph{The weight.}
For a row \((x,I)\) and terminal monomial \(I'\) as in \Cref{def:rows}, the pullback in \eqref{eq:terminal} replaces at most one \(dt_i\) by \(dT\) in each term. Let \(I''\) index the differentials in such a term. The coefficient form has to supply exactly
\[
      \mathcal H=I\cup\big(\{t_1,\ldots,t_m\}\setminus I''\big).
\]
In particular
\[
   |\mathcal H|=|I|+m-|I'|,\qquad
   (\zeta n)^{|\mathcal H|}(\zeta n)^{|I'|-|I|}=(\zeta n)^m .
\]
There is no summation over subsets of the initial jump times. By \eqref{eq:suffix} we have \(V(y)\le\Delta\). Each time coordinate in \(\mathcal H\) occurs at most once, whence
\[
            \prod_{i\in \mathcal H}\ell_i\le C_\kappa^{|\mathcal H|} e^{\kappa(V(x)+\Delta)/2}.
\]
We choose \(L\) with \(2/L\le\kappa/2\). The exponential here, the exponential part of the weight ratio and the variation term in \Cref{prop:transport} have product at most
\[
  \exp\!\left(\tfrac\kappa2(V(x)+\Delta)+\kappa(\Delta-V(x))
                       +\tfrac\kappa2(V(x)+\Delta)\right)
                       =e^{2\kappa \Delta}.
\]
This cancels the dependence on the initial variation. As \(2\kappa=\kappa_0/2\), we can insert an extra factor \(e^{\kappa_0\Delta/2}\) in the absolute integral and still integrate over the increments using \eqref{eq:productbound}.

\medskip
\noindent\emph{Summation.}
The terminal monomial and its pullback give at most \((m+1)2^m\) choices. Since \(|\mathcal H|\le m+3\), we have \((1+|\mathcal H|/n)^{|\mathcal H|/4}\le C^{m+1}(1+m/n)^{m/4}\). By \eqref{eq:productbound} the integral of the norms of the matrix products with weight \(e^{\kappa_0\Delta}\) is at most \(M^{m+1}\), and the simplex has volume \(9^m/m!\). Apart from the terms independent of variation in \eqref{eq:transport}, the absolute row integral in length \(m\ge1\), including the extra factor \(e^{\kappa_0\Delta/2}\), is therefore bounded by
\begin{equation}\label{eq:sum}
        e^{o(n)}\left[C_{\kappa_0,M}\zeta\,\frac nm(1+m/n)^{1/4}\right]^m .
\end{equation}
For \(m\le n\) summation gives \(e^{o(n)+O_{\kappa_0,M}(\zeta n)}\), by comparison with the exponential series. For \(m\ge n\) the bracket is at most \(C'_{\kappa_0,M}\zeta(n/m)^{3/4}\).

We first choose \(\epsilon_*,\zeta\) so small that the sum of the positive linear exponents from \eqref{eq:transport} and \eqref{eq:sum} is less than \(\gamma n/2\), with \(C'_{\kappa_0,M}\zeta<1/2\). Then we take \(L\) large enough for \eqref{eq:coeff} and \(2/L\le\kappa/2\), and finally \(n\) large. This gives the uniform row bound. The geometric tail for \(m>n^2\) and the extra factor \(e^{\kappa_0\Delta/2}\) for \(\Delta>n^2\) give the two tail estimates. On \eqref{eq:discard} at \(\tau=1\) we gain either \(c_0n\) or \(c_1 n^{1+\nu/2}/4\) in the exponent. Since the positive exponents are at most \(\gamma n/2+o(n)\), these parts have row variation at most \(e^{-(c_0-\gamma)n}\) for large \(n\).
\end{proof}

\section{Finite approximation}\label{sec:finite}

We first pass from the identities on test forms in \Cref{prop:remainders} to identities of measure kernels.

\begin{lemma}\label[lemma]{lem:measure}
Let \(\mathsf Z\) be a measurable diagonal weight bounded below by a positive constant. If the conjugated kernels \(\mathsf Z^{-1}R\mathsf Z,\mathsf Z^{-1}S\mathsf Z\) have bounded row variation, then they satisfy \eqref{eq:relations} as measure kernels.
\end{lemma}
\begin{proof}
For a row \(\mathfrak m\) of the first weighted kernel and rows \(\mathfrak n_x\) of the second, the product on a Borel set \(E\) is
\[
                         \int \mathfrak m(\dd x)\,\mathfrak n_x(E)
\]
where \(x\) here includes all intermediate indices. For fixed \(E\) the integrand is strongly measurable, being a countable sum of measurable scalar functions times fixed elements of \(\cD\). We define the integral first for simple functions in the indicated order of multiplication and then by approximation against \(|\mathfrak m|\). Summing over finite partitions gives the variation bound \(\|\mathfrak m\|_{\rm var}\sup_x\|\mathfrak n_x\|_{\rm var}\). Absolute convergence of the scalar integrals for fixed concatenations gives associativity. The weights cancel at intermediate indices. Since they are bounded below, undoing them leaves each fixed row of a product of finite variation.

To separate these measures we use, for \(\xi\in X\) and \(\psi\in C^\infty_c((-1,0))\), the functions
\[
           f_{\xi,\psi}(x)=\int_{-1}^0\psi(v)\one_{\{x(v)=\xi\}}\dd v .
\]
Products of these functions and their differentials times \(1_{\cD}\) are test forms. A countable family separates the paths, and generates their Borel structure since each open simplex is a countable union of compact sets on which the coordinate map is a homeomorphism onto its image.

We fix a product of differentials of these functions. Its coefficients are uniformly bounded for fixed degree. We apply any continuous linear functional on \(\cD\) to the output. Testing against all polynomials in the functions determines the resulting finite measure by the Stone--Weierstrass theorem on the product of their compact coordinate intervals. For any given list of jumps, we localize \(\psi\) near a single jump and take \(\xi\) to be one of its two labels. On a neighbourhood in that simplex the differential is a nonzero multiple of the differential of the corresponding jump time. Countably many such neighbourhoods suffice to separate every monomial, including degree zero. Since the dual separates points of \(\cD\), the operator identities on these tests give the unweighted kernel identities. Conjugating back gives the result.
\end{proof}

\begin{proof}[Proof of \Cref{prop:finite}]
We apply \Cref{prop:rows} with \(M=\|p\|_{\kappa_0}\) and use the weight \(\mathsf Z\) in \eqref{eq:diagonal}. Write \(R^{\mathsf Z}_\tau=\mathsf Z^{-1}R\mathsf Z\) and \(S^{\mathsf Z}_\tau=\mathsf Z^{-1}S\mathsf Z\) for the weighted kernels at connection parameter \(\tau\). By \Cref{lem:measure} they satisfy \eqref{eq:relations} as measure kernels for every \(0\le\tau\le1\).

\medskip
\noindent\emph{Sampling.} We retain all differential monomials at \(x\) if
\begin{equation}\label{eq:retain}
            \#\{\text{jumps of }x\}\le n^2,\qquad V(x)\le n^2,
\end{equation}
and we write \(\one_{\rm ret}\) for restriction to these indices. A column path has at most \(m\) jumps and variation at most \(\Delta\) by \eqref{eq:suffix}. Thus \Cref{prop:rows} gives
\[
                    \|R^{\mathsf Z}_\tau(1-\one_{\rm ret})\|+\|S^{\mathsf Z}_\tau(1-\one_{\rm ret})\|\le e^{-cn^2},
\]
where we decrease \(c>0\) when necessary. This one-sided bound suffices for the compression of every product in \eqref{eq:relations}, since every omitted term first leaves the retained indices through one of the displayed factors.

Only finitely many reduced label lists satisfy \eqref{eq:retain}, since all their labels lie in \(\Ball(o,n^2)\). For each such list the remaining parameters form an open ordered simplex. We partition it into finitely many small Borel sets and choose a sample point in each, using the same partition for all monomials and singletons for constant paths. For partition sets \(E_\alpha\) with representatives \(x_\alpha\), the sampled matrix of a kernel \(K\) has entries \(K(x_\alpha,E_{\alpha'})\). The indices \(\alpha,\alpha'\) include the differential monomials. By \eqref{eq:density} the result is a block in \(\cD\), and the norm \eqref{eq:row} is bounded by the row variation.

For each fixed label list and monomial, the row of each compressed kernel extends continuously in total variation to the closed simplex of jump times. By \Cref{prop:remainders} we have \(T\ge2\), so the terminal path, the pullback of its differentials and the partition set of the column are independent of the initial jump times, as in \Cref{fig:cuts}. The coefficients are continuous in those times, and the weight in \eqref{eq:diagonal} is constant for a fixed list and monomial. With \(m,\Delta\) bounded, the labels \(b_i o\) and \(h^{-1}b_i o\) lie in finite balls, so only finitely many parts of \eqref{eq:partition} are needed, and the assertion follows for these terms by dominated convergence in the time variables. The remaining terms are uniformly summable by \eqref{eq:sum} and the extra exponential weight. The argument also gives continuity in \(\tau\), uniformly up to the faces of each simplex.

If \(\mathsf A_1,\mathsf A_2\) are two compressed kernels, the error between sampling their product and multiplying the samples is at most the row norm of \(\mathsf A_1\) times the largest row oscillation of \(\mathsf A_2\) within a partition set. This follows by subtracting the sampled row under the intermediate integral. The same estimate applied twice handles triples. We may thus choose a partition making all product errors at most \(e^{-cn^2}\) uniformly for \(0\le\tau\le1\). We also require within each set
\begin{equation}\label{eq:osc}
                 \operatorname{osc}q<0.01,\qquad
                 \operatorname{osc}_{\ell^2}\pi<\tfrac14 n^{-\nu/4}.
\end{equation}

Denote the resulting finite block matrices by \(\widetilde R_\tau,\widetilde S_\tau\). They are even and odd, respectively, and depend continuously on \(\tau\). Each has norm at most \(e^{\gamma n}\) and the two errors in \eqref{eq:relations} are \(O(e^{-cn^2})\), uniformly in \(\tau\). By \eqref{eq:row} these bounds also hold after expanding the blocks into matrices over \(B\).

\medskip
\noindent\emph{The zero connection.}
At \(\tau=0\), let \(\mathsf J_n\) copy a vector to every row of degree zero with multiplier \(e^{-\kappa V(x)}\), with zero in positive degrees. Let \(\mathsf C_o\) be the coordinate projection onto the degree-zero summand at the constant path \(o\). Then \(\mathsf C_o\mathsf J_n=1\) and \(\|\mathsf J_n\|,\|\mathsf C_o\|\le1\). Put \(\mathsf B_n=\mathsf C_o\widetilde R_0\). Since the weight is constant on each sampling set for a fixed monomial, \eqref{eq:constant} gives
\[
  \widetilde S_0=0,\qquad
  \widetilde R_0=\mathsf J_n\mathsf B_n,\qquad
  p\mathsf B_n=\mathsf B_n,\qquad
  \|\mathsf B_n\mathsf J_n-p\|_0\le e^{-cn^2}.
\]
Only the last relation incurs an error, from the omitted columns in \eqref{eq:retain}. The same formula for \(\mathsf J_n\) on all rows has norm at most one, so the one-sided estimate bounds this error.

Set
\[
   \mathsf B_n^\sharp=\mathsf B_n+(p-\mathsf B_n\mathsf J_n)\mathsf C_o .
\]
Then \(\mathsf B_n^\sharp\mathsf J_n=p\) and \(p\mathsf B_n^\sharp=\mathsf B_n^\sharp\). Since \(\widetilde R_0\) is even and \(\mathsf B_n=\mathsf C_o\widetilde R_0\), \(\mathsf B_n^\sharp\) vanishes on the odd summand. Thus \(\mathsf J_n\mathsf B_n^\sharp=p_{\rm ev}\oplus0\) for an idempotent \(p_{\rm ev}\) on the even summand. The maps \(\mathsf J_n p\) and \(\mathsf B_n^\sharp\) identify the images of \(p\) and \(p_{\rm ev}\), so \([p_{\rm ev}]=[p]\). Moreover
\[
          \|p_{\rm ev}\oplus0-\widetilde R_0\|
          \le\|\mathsf J_n\|\,\|p-\mathsf B_n\mathsf J_n\|_0\,\|\mathsf C_o\|
          \le e^{-cn^2}.
\]

\medskip
\noindent\emph{The endpoint of small propagation.}
Using \eqref{eq:position}, we assign to each summand indexed by \((x,I)\) the probability measure
\[
                z(x)=
        \begin{cases}
           \pi(x)&q(x)>0.70,\\
           \delta_o&q(x)\le 0.70.
        \end{cases}
\]
All \(d_0\) rows in this block have the same measure, whose support has at most \(N_r\) elements, independently of \(n\). For row and column sample points \(x,y\), we retain in the corresponding block of \(\widetilde R_1,\widetilde S_1\) just the coefficients at \(g\in\Gh\) satisfying
\begin{equation}\label{eq:near}
             q(x),q(y)>0.70,\qquad
                    \|\pi(x)-\bar g\pi(y)\|_2\le n^{-\nu/4}.
\end{equation}
This is a measurable restriction of the densities, including the scalar part with \(\bar\star=e\). Write \(R^\circ,S^\circ\) for the resulting matrices. By \eqref{eq:density} we may impose the restriction before pushforward, with \(\bar g=h\). For every path in the sampled column, \eqref{eq:osc} bounds the change in \(q\) by \(0.01\) and the change in \(\pi\) in \(\ell^2\)-norm by \(\tfrac14n^{-\nu/4}\). Since \(q\) is invariant and \(\pi\) is equivariant, every omitted contribution lies in \eqref{eq:discard}. By \Cref{prop:rows} and \(c_0=10\gamma\),
\[
   \max\{\|R^\circ-\widetilde R_1\|,\|S^\circ-\widetilde S_1\|\}
       \le e^{-9\gamma n}.
\]
The union of the two supports in \eqref{eq:near} has cardinality at most \(2N_r\). Passing from \(\ell^2\) to \(\ell^1\) gives
\[
   \max\{\prop_z(R^\circ),\prop_z(S^\circ)\}
       \le \sqrt{2N_r}\,n^{-\nu/4}.
\]
Thus we may take \(N_X=N_r\), \(C_{\rm prop}=\sqrt{2N_r}\) and \(\delta=\nu/4\).

\medskip
\noindent\emph{Joining the endpoints.}
We join \((p_{\rm ev}\oplus0,0)\) to \((\widetilde R_0,\widetilde S_0)\) by a line segment, follow the sampled family, and join \((\widetilde R_1,\widetilde S_1)\) to \((R^\circ,S^\circ)\) by a second line segment. We reparametrize the resulting path by \(\lambda\in[0,1]\). Along either segment the norms are \(O(e^{\gamma n})\). Both relations in \eqref{eq:relations} have degree at most three, so their errors change by at most \(O(e^{2\gamma n})\) times the length of the segment. The errors along the full path are therefore
\[
                        O(e^{-cn^2+2\gamma n}+e^{-7\gamma n}).
\]
Taking \(\eta=2\gamma\) proves the required bounds for large \(n\).
\end{proof}

This completes the proofs of \Cref{thm:transfer,thm:open}.

\section{The Bost assembly map}\label{sec:assembly}

\subsection{The Dirac triangle and descent}

We write \(KK^G\) for the triangulated Kasparov category of separable \(G\)-\(C^*\)-algebras over the given ground field~\cite[Sections~1.1, 2.1 and~2.3]{MN}.

\begin{definition}\label{def:wc}
A separable \(G\)-\(C^*\)-algebra \(N\) is \emph{weakly contractible} if
\[
                     \Res_K^G N=0\quad\text{in }KK^K
                     \qquad(K\le G\text{ compact}).
\]
We write \(\ci\) for the objects of \(KK^G\) isomorphic to \(\Ind_K^G D\) for a compact subgroup \(K\) and a separable \(K\)-\(C^*\)-algebra \(D\), and \(\langle\ci\rangle\) for the localizing subcategory they generate.
\end{definition}

For every separable \(G\)-\(C^*\)-algebra \(A\), Meyer and Nest~\cite[Theorem~4.7]{MN} give an exact triangle
\begin{equation}\label{eq:triangle}
             \Susp N_A\longrightarrow P_A\xrightarrow{D_A} A
                             \longrightarrow N_A
\end{equation}
with \(P_A\in\langle\ci\rangle\) and \(N_A\) weakly contractible.

\begin{proposition}\label[proposition]{prop:criterion}
Let \(G\) be fixed, and suppose that for every weakly contractible separable complex \(G\)-\(C^*\)-algebra \(N\) we have \(K_*(L_G(N))=0\). Then \Cref{thm:bost} holds for \(G\).
\end{proposition}

We will use naturality for several comparison maps, including the change of group in \Cref{cor:discrete}.

\begin{lemma}\label[lemma]{lem:naturality}
Let \(\mathcal U,\mathcal V\colon KK^G\to\mathrm{Ab}\) be additive functors. A family of homomorphisms \(\mathcal U(A)\to\mathcal V(A)\) natural for equivariant \(*\)-homomorphisms is natural for all morphisms in \(KK^G\).
\end{lemma}
\begin{proof}
On separable \(G\)-\(C^*\)-algebras these arrows form a functor to the arrow category of abelian groups. It is stable, split exact and homotopy invariant because both endpoint functors have these properties. By the universal property of \(KK^G\)~\cite[Theorem~6.6 and Section~9]{Mey}, the arrow functor extends to \(KK^G\). Uniqueness identifies its endpoints with \(\mathcal U\) and \(\mathcal V\), so the resulting commutative squares give naturality.
\end{proof}

For a separable \(G\)-\(C^*\)-algebra \(A_0\) put
\[
       \mathcal F_j(A_0)=K_j(L_G(A_0)),\qquad \mathcal R_j(A_0)=K_j(A_0\rtimes_rG).
\]
The reduced norm is bounded by the \(L^1\)-norm, so we have a map \(i_{A_0}\colon\mathcal F_j(A_0)\to\mathcal R_j(A_0)\).

\begin{lemma}\label[lemma]{lem:descent}
The functors \(\mathcal F_j,\mathcal R_j\) extend to homological functors on \(KK^G\) commuting with countable direct sums. The maps \(i_{A_0}\) are natural for morphisms in \(KK^G\).
\end{lemma}
\begin{proof}
For \(\mathcal R_j\) we use reduced descent followed by \(K\)-theory~\cite[Section~3.2]{MN}. For \(\mathcal F_j\) we use the universal property of equivariant \(KK\)-theory~\cite[Theorem~6.6 and Section~9]{Mey}. An equivariant homotopy induces a homotopy of maps on the \(L^1\) crossed products by dominated convergence. An extension split by an equivariant \(*\)-homomorphism stays split on applying \(L_G\), so the long exact sequence in \(K\)-theory gives split exactness. The construction of the boundary maps by lifting invertible matrices~\cite[Section~8.3 and Theorem~9.3.1]{Bla} applies over \(\R\) as well, and the sequence is periodic by~\cite{Kar}.

For equivariant stability let \(\mathbf U\) be a strongly continuous unitary or orthogonal representation on a nonzero separable Hilbert space \(\mathfrak H\), and write \(\cK(\mathfrak H)\) for the compact operators. For the two actions \(\Ad \mathbf U\otimes\alpha\) and \(1\otimes\alpha\) on \(\cK(\mathfrak H)\otimes A_0\), the map
\begin{equation}\label{eq:inner}
                  f(g)\longmapsto f(g)(\mathbf U_g\otimes1)
\end{equation}
is an isometric isomorphism from the first \(L^1\) crossed product onto the second. Right multiplication of a fixed compact operator by \(\mathbf U_g\) is norm continuous in \(g\), as one sees by finite rank approximation. Thus the formula preserves Bochner measurability. Multiplicativity follows from
\[
 c_g(\Ad \mathbf U_g\otimes\alpha_g)(d_h)(\mathbf U_{gh}\otimes1)
     =c_g(\mathbf U_g\otimes1)(1\otimes\alpha_g)(d_h)(\mathbf U_h\otimes1).
\]
The inverse multiplies each coefficient on the right by \(\mathbf U_g^*\otimes1\). The isomorphisms respect corner embeddings for \(\mathfrak H\subset \mathfrak H\oplus \mathfrak H'\). With the trivial action on the first factor, finite matrix corners in any orthonormal basis extending one of \(\mathfrak H\) have dense union. Moreover
\(L_G(M_l(A_0))\cong M_l(L_G(A_0))\) as topological algebras for each finite \(l\). Matrix stability and continuity therefore give an isomorphism on \(\mathcal F_j\) for the corner embedding.

The universal property gives the unique extension of \(\mathcal F_j\) to \(KK^G\). Naturality of \(i_{A_0}\) now follows from \Cref{lem:naturality}. For countable \(C^*\)-direct sums, finite subsums give a dense union in either crossed product, so both functors commute with such sums.

It remains to verify exactness on triangles for \(\mathcal F_j\). Every exact triangle is isomorphic to the mapping cone triangle of an equivariant \(*\)-homomorphism \(f\colon A_0\to A_1\)~\cite[Sections~2.1 and~2.3]{MN}. We use the mapping cylinder
\[
   Z_f=\{(b,h)\in A_0\oplus C([0,1],A_1):h(1)=f(b)\}.
\]
Evaluation at zero has kernel \(\operatorname{cone}(f)\) and bounded equivariant linear section \(c\mapsto(0,t\mapsto(1-t)c)\). After applying \(L_G\) this section acts pointwise and the sequence remains exact. The inclusion \(A_0\to Z_f\), \(b\mapsto(b,\operatorname{const} f(b))\), is an equivariant homotopy equivalence and its composite with evaluation at zero is \(f\). This gives exactness at the middle term of
\[
    \mathcal F_j(\operatorname{cone}(f))\longrightarrow \mathcal F_j(A_0)
                         \xrightarrow{\mathcal F_j(f)} \mathcal F_j(A_1).
\]
Rotating triangles gives the assertion.
\end{proof}

The suspension isomorphisms \eqref{eq:suspension} identify \(\mathcal F_0(\Susp^j A_0)\) with \(\mathcal F_j(A_0)\). These identifications commute with the maps to reduced crossed products and are natural on \(KK^G\) by \Cref{lem:naturality}.

\subsection{Assembly and the reduction to weakly contractible coefficients}

We take a second countable locally compact model for \(\EG\) as in~\cite[Section~7]{MN}. We represent \(j\) by a nonnegative integer modulo the period of \(K\)-theory. Let \(Y\) range over its closed \(G\)-invariant subspaces with \(Y/G\) compact. The domain of assembly is
\begin{equation}\label{eq:top}
 \Ktop_j(G,A)=\colim_Y KK^G(C_0(Y),\Susp^j A).
\end{equation}
The transition maps are induced by restriction of functions. We choose \(c\in C_c(Y)\), \(c\ge0\), with
\[
                     \int_G c(g^{-1}y)\dd g=1 .
\]
Such a function is obtained by taking a nonnegative compactly supported function positive on a compact set meeting every orbit and dividing by its orbital integral. Let \(\Delta_G\) be the modular function of \(G\). For the convention \(f^*(g)=\Delta_G(g^{-1})\alpha_g(f(g^{-1})^*)\) on the involution, we set
\begin{equation}\label{eq:cutoffelem}
           e_Y(g)(y)=\Delta_G(g)^{-1/2}\sqrt{c(y)c(g^{-1}y)} .
\end{equation}
Properness makes the support in \(G\) compact. In the convolution square the modular factors multiply to \(\Delta_G(g)^{-1/2}\) and the integral of the middle factor is one. Thus \(e_Y\) is a self-adjoint idempotent in \(L_G(C_0(Y))\). Interpolation between cutoff functions shows that \([e_Y]\) is independent of \(c\), and restriction to a smaller \(Y\) preserves this class.

In degree zero the two assembly maps are given by
\begin{equation}\label{eq:cutoffprojection}
        \mu^1_A(x)=\mathcal F_0(x)[e_Y],\qquad
        \mu^r_A(x)=\mathcal R_0(x)i_{C_0(Y)}[e_Y],
         \qquad x\in KK^G(C_0(Y),A).
\end{equation}
Here we have suppressed \(G\) from the subscripts. In other degrees the assembly maps are defined in the same way after suspension. The second formula is the Baum--Connes map. By \Cref{lem:descent} both maps are natural on \(KK^G\) and
\begin{equation}\label{eq:factor}
                          i_A\mu^1_A=\mu^r_A.
\end{equation}

For complex coefficients the first formula is Lafforgue's assembly map for the unconditional completion \(L^1\)~\cite[pp.~42--43 and Propositions~1.7.4 and~1.7.6]{LafInv}. His descent followed by the action on \(K\)-theory respects Kasparov products by~\cite[Proposition~1.6.10]{LafInv}. On an equivariant \(*\)-homomorphism it gives the map induced by the homomorphism of completions, by descent of the standard module~\cite[Proposition-Definition~1.5.5 and Proposition~1.6.1]{LafInv}. Uniqueness in \Cref{lem:descent} identifies the action with \(\mathcal F_j\). Over the reals we use the same cutoff projection and the real universal property.

\begin{lemma}[Real descent]\label[lemma]{lem:real}
Let \(f\colon D_1\to D_2\) be a continuous homomorphism of real Banach algebras. If its complexification induces an isomorphism on \(K\)-groups in all degrees, then so does \(f\). In particular, \(K_*(D_\C)=0\) implies \(K_*(D)=0\) for a real Banach algebra \(D\).
\end{lemma}
\begin{proof}
Karoubi's descent theorem~\cite[Theorem~3]{KarDes} identifies the \(K\)-theory space of \(D\) with the homotopy fixed points of the \(K\)-theory space of \(D_\C\) under conjugation. For a nonunital algebra we take the homotopy fibre of the map from the unitization to the scalars, which commutes with homotopy fixed points. The weak equivalence induced by \(f_\C\) thus gives a weak equivalence on real \(K\)-theory spaces. Taking \(D_2=0\) gives the last assertion.
\end{proof}

\begin{lemma}\label[lemma]{lem:comparison}
If \(A_0\in\langle\ci\rangle\), then \(i_{A_0}\colon \mathcal F_j(A_0)\to \mathcal R_j(A_0)\) is an isomorphism for all \(j\).
\end{lemma}
\begin{proof}
By \Cref{lem:descent} and \eqref{eq:suspension} the class of such objects is closed under suspension and its inverse, satisfies two out of three for exact triangles and is closed under countable direct sums. It suffices to consider \(A_0=\Ind_K^G D\).

For complex \(A_0\) this is a proper \(G\)-algebra over \(G/K\). By Lafforgue's comparison lemma~\cite[Lemma~1.7.8]{LafInv} the maps from the common auxiliary completion of \(C_c(G,A_0)\) to \(L_G(A_0)\) and to \(A_0\rtimes_rG\) both induce isomorphisms on \(K\)-theory. The second map factors through the first by the comparison homomorphism, proving the assertion.

For real \(A_0\), complexification commutes with induction and with the reduced crossed product, as one sees from the defining functions and the regular representation, respectively. Also \(L_G(A_0)_\C\cong L_G(A_{0,\C})\) as topological algebras by pointwise complexification, with inverse given by the bounded real and imaginary part maps. The complexified comparison is therefore the comparison just proved. \Cref{lem:real} gives the result.
\end{proof}

\begin{proof}[Proof of \Cref{prop:criterion} for separable coefficients]
The complexification of a weakly contractible real algebra \(N\) is weakly contractible~\cite[Proposition~10.6]{MN}. Applying \Cref{lem:real} to \(L_G(N)\) gives vanishing over \(\R\) as well.

In the Dirac triangle \eqref{eq:triangle}, the algebra \(N_A\) is weakly contractible. By the hypothesis and \Cref{lem:descent}, \(\mathcal F_j(D_A)\) is an isomorphism. By~\cite[Theorem~5.2]{MN}, \(\mu^r_{P_A}\) and the map \(D_{A*}\colon\Ktop_j(G,P_A)\to\Ktop_j(G,A)\) induced by \(D_A\) are isomorphisms. Applying \eqref{eq:factor} at \(P_A\) and using naturality gives
\begin{equation}\label{eq:dirac}
          \mu_A^1=\mathcal F_j(D_A)\,i_{P_A}^{-1}\,\mu^r_{P_A}\,D_{A*}^{-1}.
\end{equation}
The inverse of the comparison map here exists by \Cref{lem:comparison}. Hence all four factors are isomorphisms.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{prop:criterion}]
Choose a countable dense subgroup \(\Gamma_0\le G\). The \(\Gamma_0\)-translates of any countable subset of \(A\) generate a separable \(G\)-invariant \(C^*\)-subalgebra by strong continuity. Such subalgebras \(A_0\) form a directed family. The union of the \(L_G(A_0)\) is dense in \(L_G(A)\), giving \(\colim_{A_0} \mathcal F_j(A_0)=\mathcal F_j(A)\). On the topological side, for each \(Y\) in \eqref{eq:top} we have
\begin{equation}\label{eq:separable}
    \colim_{A_0} KK^G(C_0(Y),\Susp^j A_0)\ \cong\ KK^G(C_0(Y),\Susp^j A).
\end{equation}
We use the separable reduction of~\cite[Remark~3.2]{Ska85} and~\cite[Lemma~2.1(1) and Section~2.1]{AAS}. For both cycles and homotopies we take the separable submodule to be invariant under \(\Gamma_0\), hence under \(G\) by continuity. For a cycle \((\mathcal E_A,\mathsf F)\) and every \(a\in C_0(Y)\), norm continuity of \(g\mapsto(g(\mathsf F)-\mathsf F)a\) extends the equivariance condition from \(\Gamma_0\) to \(G\). The same argument applies to homotopies and to suspensions \(C_0(\R^j,A)\).

Thus assembly for an arbitrary \(A\) is computed by applying \eqref{eq:cutoffprojection} over a separable \(A_0\) and passing to \(A\). Naturality makes this independent of \(A_0\) and preserves \eqref{eq:factor}. Taking the colimit over \(A_0\) and then over \(Y\) proves the proposition.
\end{proof}

\subsection{Almost connected groups and the proof of the main theorem}\label{sec:almost}

\begin{proposition}\label[proposition]{prop:almost}
Let \(H\) be almost connected and \(N\) a weakly contractible separable complex \(H\)-\(C^*\)-algebra. Then \(K_*(L_H(N))=0\).
\end{proposition}

\begin{proof}
Let \(\mathrm{pr}\colon H\to Q\) be the quotient by the amenable radical. By Burger and Monod~\cite[Theorem~3.3.3]{BM}, \(Q^\circ\) is a semisimple Lie group with trivial centre and \(Q^\circ\times Z_Q(Q^\circ)\) is open of finite index in \(Q\). The quotient \(Q/Q^\circ\) is compact as a continuous image of \(H/H^\circ\). The centralizer \(Z_Q(Q^\circ)\) identifies with an open subgroup of this compact group, so it too is compact. This compact normal subgroup is trivial~\cite[Lemma~3.3.2]{BM}. Thus \(Q\) is a Lie group with finitely many components.

Let \(K\) be a maximal compact subgroup of \(Q\), \(\widetilde K=\mathrm{pr}^{-1}(K)\) and \(\mathbb X=Q/K=H/\widetilde K\). The group \(\widetilde K\) is amenable. Since \(N|_{\widetilde K}\) is weakly contractible, Meyer and Nest~\cite[Theorem~8.5]{MN} give
\begin{equation}\label{eq:amenable}
                             N|_{\widetilde K}=0\quad\text{in }KK^{\widetilde K} .
\end{equation}
If \(Q\) is compact this proves the proposition by \Cref{lem:descent}. Otherwise \(Q=Q^\circ K\), and \(K\cap Q^\circ\) is a maximal compact subgroup of \(Q^\circ\). Thus \(\mathbb X\) is the symmetric space of \(Q^\circ\), with a \(Q\)-invariant Riemannian metric of nonpositive sectional curvature on which \(Q\) acts properly by isometries~\cite[proofs of Lemma~4.4 and Proposition~4.5]{CEN}. As a Riemannian symmetric space, \(\mathbb X\) is complete and simply connected, and its curvature tensor is parallel, hence bounded.

Let \(\mathrm{Cl}_0(\mathbb X)\) be the graded algebra of sections vanishing at infinity of the complex Clifford algebra bundle of \(T^*\mathbb X\). The Dirac and dual Dirac elements give
\[
          \gamma_{\mathbb X}=\eta_{\mathbb X}\otimes_{\mathrm{Cl}_0(\mathbb X)}[d_{\mathbb X}]\in KK^Q(\C,\C).
\]
We put \(\lambda_{\mathbb X}(g)=\operatorname{dist}_{\mathbb X}(K,gK)\). By Lafforgue~\cite[Section~3.1 and Theorem~3.2.1]{LafInv}, for every integer \(i\ge1\) we have
\begin{equation}\label{eq:gamma}
             \iota(\gamma_{\mathbb X})=1
                  \quad\text{in }KK^{\ban}_{Q,\lambda_{\mathbb X}/i}(\C,\C),
\end{equation}
where \(\iota\) denotes passage to Banach \(KK\)-theory with the indicated growth bound.

We first pull back the Dirac factorization to \(H\) in ordinary \(KK\)-theory. Under the equivalence
\[
                 KK^{H\ltimes(H/\widetilde K)}\simeq KK^{\widetilde K}
\]
given by the fibre over \(\widetilde K\)~\cite[Section~3.2]{MN}, the \(H\)-algebra \(C_0(\mathbb X,N)\) with diagonal action corresponds to \(N|_{\widetilde K}\). By \eqref{eq:amenable} its identity class vanishes over \(\mathbb X\). We take the fibrewise exterior product with \(\mathrm{pr}^* \mathrm{Cl}_0(\mathbb X)\) and forget the \(\mathbb X\)-structure. The resulting identity class is that of
\[
       C_0(\mathbb X,N)\otimes_{C_0(\mathbb X)}\mathrm{pr}^* \mathrm{Cl}_0(\mathbb X)
                     \cong N\otimes \mathrm{pr}^* \mathrm{Cl}_0(\mathbb X).
\]
The fibrewise product here is the exterior product followed by restriction to the diagonal~\cite[Section~3.2]{MN}. With the Clifford grading, tensoring a cycle with the identity uses the graded tensor product. Compactness is preserved since the tensor product of a compact module operator with left multiplication by a section is compact, and restriction to the diagonal respects homotopies. It follows that the exterior product of \(\mathrm{pr}^*\gamma_{\mathbb X}\) with the identity of \(N\) factors through a zero object. In particular
\begin{equation}\label{eq:gammaordinary}
                 \mathrm{pr}^*\gamma_{\mathbb X}\otimes1_N=0\quad\text{in }KK^H(N,N).
\end{equation}

Pulling back \eqref{eq:gamma} along \(\mathrm{pr}\) replaces \(\lambda_{\mathbb X}\) by \(\lambda_H=\lambda_{\mathbb X}\circ\mathrm{pr}\). Precomposition of the actions with \(\mathrm{pr}\) gives growth bound \(e^{\lambda_H(h)/i}\) on the right module and the corresponding bound for \(h^{-1}\) on the left module. The compactness and continuity conditions are preserved. The definitions of length and of these cycles~\cite[Definitions~1.2.1 and~1.2.2]{LafInv} allow \(\lambda_H\) to vanish on the kernel of \(\mathrm{pr}\). We can now tensor over \(H\) with \(N\), with its given action. Compatibility of the exterior products~\cite[Lemma~1.6.3 and the formula following Theorem~1.7.12]{LafInv} gives
\begin{equation}\label{eq:gammaban}
       1_N=\iota(\mathrm{pr}^*\gamma_{\mathbb X})\otimes^{\ban}1_N
           =\iota\big(\mathrm{pr}^*\gamma_{\mathbb X}\otimes1_N\big)=0
              \quad\text{in }KK^{\ban}_{H,\lambda_H/i}(N,N)
\end{equation}
by \eqref{eq:gammaordinary}. In this application both tensor comparison maps identify \(\C\widehat\otimes_\pi N\) with \(N\).

The lengths \(\lambda_H/i\) tend to zero uniformly on compact sets. By~\cite[Proposition~1.7.1]{LafInv}, \eqref{eq:gammaban} implies that the unweighted identity class acts by zero on \(K_*(L_H(N))\) after descent for the unconditional completion \(L^1(H)\). Descent of the identity is the standard module and acts by the identity~\cite[Proposition~1.2.9, Lemma~1.5.2 and Proposition-Definition~1.5.5]{LafInv}. This proves the proposition.
\end{proof}

\begin{proof}[Proof of \Cref{thm:bost}]
Let \(N\) be a weakly contractible separable complex \(G\)-\(C^*\)-algebra. For each open almost connected subgroup \(H\), the restriction of \(N\) to \(H\) is weakly contractible because every compact subgroup of \(H\) is compact in \(G\). Thus \Cref{prop:almost} gives \(K_*(L_H(N))=0\). By \Cref{thm:open} we have \(K_*(L_G(N))=0\), and \Cref{prop:criterion} completes the proof.
\end{proof}

We now extend assembly to an arbitrary discrete group \(\Gamma\) by passage to the directed union of its countable subgroups, as in the injective case of~\cite[Theorem~1.8(ii)]{BEL}. We use counting measure on all subgroups. For a \(\Gamma\)-\(C^*\)-algebra \(A\) we set
\begin{equation}\label{eq:discretetop}
       \Ktop_j(\Gamma,A)=\colim_{H\le\Gamma,\ H\ \mathrm{countable}}\Ktop_j(H,A),
\end{equation}
using the restricted actions on \(A\). For countable subgroups \(H\le J\) and separable \(A\), a representative \(x\in KK^H(C_0(Y),\Susp^j A)\) in \eqref{eq:top} corresponds by the open subgroup adjunction~\cite[Section~3.2]{MN} to a unique class
\[
 \widehat x\in KK^J(C_0(Y^J),\Susp^j A),\qquad
 Y^J=J\times_H Y,\qquad \iota_Y^*\Res_H^J\widehat x=x,
\]
where \(\iota_Y\colon C_0(Y)\to C_0(Y^J)\) extends functions by zero from the identity coset. The transition map sends \(x\) to \(f_*\widehat x\), where \(f\colon Y^J\to\underline E J\) is a classifying map with target restricted to its image. It is proper since \(Y^J\) is \(J\)-compact and \(\underline E J\) is proper. The maps compose by transitivity of induction and uniqueness of classifying maps up to equivariant homotopy. For arbitrary \(A\) we use \eqref{eq:separable}, since countability of \(J\) ensures that each separable \(H\)-invariant subalgebra lies in a separable \(J\)-invariant one. For countable \(\Gamma\) this recovers \eqref{eq:top} since \(\Gamma\) is terminal.

\begin{corollary}\label[corollary]{cor:discrete}
For every discrete group \(\Gamma\), every real or complex \(\Gamma\)-\(C^*\)-algebra \(A\) and every \(j\in\Z\), the Bost assembly map
\[
       \mu^1_{\Gamma,A}\colon \Ktop_j(\Gamma,A)\longrightarrow
                   K_j(\ell^1(\Gamma,A))
\]
is an isomorphism.
\end{corollary}
\begin{proof}
For \(H\le J\) as above and separable \(A\), extension by zero \(u_A\colon\ell^1(H,A)\to\ell^1(J,A)\) induces a natural transformation on \(KK^J\) by \Cref{lem:naturality,lem:descent}, with the first functor composed with restriction to \(H\). Extending a cutoff function on \(Y\) by zero to \(Y^J\) gives a cutoff function whose projection is \(u_{C_0(Y^J)}\big(L_H(\iota_Y)(e_Y)\big)\) by \eqref{eq:cutoffelem}. A cutoff function on \(f(Y^J)\) also pulls back to one on \(Y^J\), so naturality, \eqref{eq:cutoffprojection} and \(\iota_Y^*\Res_H^J\widehat x=x\) give
\[
       \mu^1_{J,A}(f_*\widehat x)=(u_A)_*\,\mu^1_{H,A}(x),
\]
first in degree zero for separable \(A\), then in general by suspension and \eqref{eq:separable}. Every element of \(\ell^1(\Gamma,A)\) has countable support, so continuity gives \(K_j(\ell^1(\Gamma,A))\cong\colim_H K_j(\ell^1(H,A))\). Under this identification and \eqref{eq:discretetop}, the assembly map \(\mu^1_{\Gamma,A}=\colim_H\mu^1_{H,A}\) is an isomorphism by \Cref{thm:bost}.
\end{proof}

\section{Comparison maps and traces}\label{sec:consequences}

\begin{proof}[Proof of \Cref{cor:comparison}]
The composite of the Bost map with the comparison map is the Baum--Connes map, as recalled in \Cref{sec:assembly}.
\end{proof}

\begin{proof}[Proof of \Cref{cor:maximal}]
The maximal norm is bounded by the \(L^1\)-norm. For separable coefficients, Kasparov's maximal descent over \(\R\) and \(\C\)~\cite[Theorem~3.11]{Kas88} makes \(A\mapsto K_j(A\rtimes_{\max}G)\) a functor on \(KK^G\). By \Cref{lem:naturality,lem:descent} the comparison maps to this functor are natural on \(KK^G\). Applying them to the cutoff class in \eqref{eq:cutoffprojection} identifies the composite with maximal assembly. For general \(A\) we pass to the colimit over separable invariant subalgebras as in \eqref{eq:separable}, since the maximal crossed product commutes with inductive limits. The claim follows from \Cref{thm:bost}.
\end{proof}

\begin{proof}[Proof of \Cref{cor:trace}]
The entries of \(e\) are supported on a countable subgroup \(G'\), and \(e\) is an idempotent matrix over \(\ell^1(G')\). Since \(\Lambda^{G'}\subseteq\Lambda^G\), we may assume that \(G\) is countable. By \Cref{thm:bost} with \(A=\C\), the class \([e]\in K_0(\ell^1(G))\) is \(\mu^1(x)\) for some \(x\in\Ktop_0(G)\). By \Cref{cor:comparison} and its proof, the image of \([e]\) in \(K_0(C^*_r(G))\) is the image of \(x\) under the Baum--Connes assembly map. In \(C^*_r(G)\) the idempotent \(e\) is similar to a projection~\cite[Proposition~4.6.2]{Bla}, so the dimension of the image of \([e]\) in \(K_0\) of the group von Neumann algebra is \(\operatorname{tr}(e)\). By~\cite[Theorem~0.3]{Lue}, this dimension lies in \(\Lambda^G\).
\end{proof}

\begin{proof}[Proof of \Cref{cor:idempotent}]
For torsion-free \(G\) we have \(\Lambda^G=\Z\), so the first assertion follows from \Cref{cor:trace}. Let \(e\in\ell^1(G)\) be an idempotent. In \(C^*_r(G)\) it is similar to a projection \(p\)~\cite[Proposition~4.6.2]{Bla}, and \(\operatorname{tr}(p)=\operatorname{tr}(e)\in\Z\). Since \(0\le p\le1\) and the canonical trace is a faithful state, either \(\operatorname{tr}(p)=0\) and \(p=0\), or \(\operatorname{tr}(1-p)=0\) and \(p=1\). Hence \(e=0\) or \(e=1\).
\end{proof}

\Cref{cor:idempotent} also follows directly from the \(\ell^1\)-Bass conjecture~\cite{Bass}: for torsion-free \(G\) the Hattori--Stallings trace of an idempotent matrix \(e\) over \(\ell^1(G)\) is supported on the identity, so \(\operatorname{tr}(e)\) is the trace of the idempotent complex matrix obtained from \(e\) by the augmentation \(\ell^1(G)\to\C\), which is an integer. For countable torsion-free groups, the second assertion also follows from \Cref{thm:bost} and~\cite[Corollary~1.6]{BCM}. \Cref{cor:idempotent} gives another proof of Kaplansky's idempotent conjecture in characteristic zero, proved by OpenAI~\cite{OAIkap}: an idempotent in \(R[G]\), for a commutative domain \(R\) of characteristic zero, has finitely many nonzero coefficients; the subring they generate has a field of fractions finitely generated over \(\mathbb Q\), which embeds into \(\C\), and \(\C[G]\subset\ell^1(G)\). Similarly, \Cref{thm:bost} and~\cite[Theorem~1.4 and Lemma~1.5(a)]{BCM} give another proof of the \(\ell^1\)-Bass conjecture~\cite{Bass}. By contrast, the reduced group \(C^*\)-algebra of a torsion-free group can contain projections other than \(0\) and \(1\)~\cite{OAIkk}, so \Cref{cor:idempotent} does not extend from \(\ell^1(G)\) to \(C^*_r(G)\).

\subsection*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\end{document}